\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\cO}{\mathcal O}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\vp}{v_p}
\newcommand{\one}{\boldsymbol{1}}
\newcommand{\e}{\boldsymbol{e}}

\newcommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\title[Six lines and cyclic covers]{The middle ordinate of the Newton polygon of six lines and cyclic covers of the plane}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={The middle ordinate of the Newton polygon of six lines and cyclic covers of the plane}}
\begin{document}
\begin{abstract}
For six lines in general position and six nontrivial characters
with trivial product, we prove that the generic Newton polygon
can differ from its averaged comparison polygon only at the
third ordinate. For every prime and every period the displacement
is integral after division by the extension degree over the character field. We bound it below by a matching
of failed digit intervals, including arcs across other marked places,
and above by a comparison with six
points on a conic. We give a finite test for its exact value and
construct primitive periods with arbitrarily large displacement
despite a single failure between successive marks.
Generic equality is characterized by six digit conditions in every
prime at most thirty-one, with unbounded periods. The same criterion
works at all primes when changes between marked weights avoid
interior weight three. We also treat changes with a single such
weight at which all six prefix conditions already hold.
For cyclic covers of the complement we prove that equality for
the merged polygon is equivalent at each point to equality in
every nontrivial character.
\end{abstract}
\maketitle\enlargethispage{4pt}
\tableofcontents
\section{Introduction and main results}
Adolphson and Sperber formulate an averaged lower bound for
projective character sums in \cite[Conjecture~3.1]{AS}. In
projective space the relevant smooth transverse case already
has that bound by \cite[Theorem~4.7]{AS}, reporting work of
Dollarhide. We ask for the actual generic polygon of six lines,
including how far it can lie above the bound. The two-weight
result of \cite[Theorem~10.2]{L} provides a starting point.
We establish an interval test for equality and give a finite verification for primes through thirty-one in Sections~\ref{sec:arithmetic}--\ref{sec:certificate}.

Theorems~\ref{polygon} and~\ref{algorithm} concern all primes
and the whole generic polygon. The proof compares the plane with
binary forms on a conic, then uses integral estimates for iterated
exterior powers to move back to the general arrangement. We
prove endpoint constancy throughout the family. We derive the transfer explicitly to specify the normalization.

Let $p$ be a prime, $Q=p^a$, $a\ge1$, and $L=Q-1$. Set $n=m=3$.
On $\PP^2$ take the three coordinate forms and the three forms
$\sum_i M_{ij}x_i$, and call this list $f_1,\ldots,f_6$.
General position means every three are independent, equivalently
all square minors of $M$ are nonzero. Choose integers $0<N_i<L$
with $\sum_i N_i\equiv0\bmod L$, and put $\theta_i=N_i/L$.
For $h,r\ge1$ and $M$ over $\F_{Q^h}$ define
\[
 S_{h,r}(M)=\sum_{x\in\PP^{2}(\F_{Q^{hr}})}
       \prod_{i=1}^{6}[f_i(x)]^{(Q^{hr}-1)\theta_i},\qquad
 P_h(T)=\exp\left(-\sum_{r\ge1}S_{h,r}(M)\frac{T^r}{r}\right).
\]
Here $[\,\cdot\,]$ denotes Teichm\"uller lifting with $[0]=0$.
The product does not depend on the projective representative.
We use $v_p(p)=1$. In general position $P_h$ is a polynomial
of degree six, as recalled below.

For indices $c$ modulo $a$ let $\theta_{i,c}$ be the representative
in $(0,1)$ of $p^{-c}\theta_i$ in $L^{-1}\Z/\Z$. Define
\[
 w_c=\sum_i\theta_{i,c},\quad d_{i,c}=p\theta_{i,c+1}-\theta_{i,c},
 \quad b_c=(3-w_c)_+,\quad b=\sum_c b_c,\qquad t_+=\max(0,t).
\]
The weights $w_c$ lie in $\{1,2,3,4,5\}$. The $d_{i,c}$ are
the base-$p$ digits of $N_i$, starting with the units place,
and sum over $i$ to $pw_{c+1}-w_c$.
Write $a_j=\#\{c:w_c=j\}$. The six target valuations are
\begin{equation}\label{target}
 b,\quad b+a_3,\quad b+a_3,\quad b+a_3+a_2+a_4,\quad
 b+a_3+a_2+a_4,\quad b+2a_3+a_2+a_4.
\end{equation}
These are $a$ times the averaged slopes of \cite{L}.
Contact means that the ordered valuations of the reciprocal roots
of $P_h$, divided by $h$, agree with \eqref{target}. Generic
contact requires a nonempty Zariski open in general position over
$\overline{\F}_p$ with contact over every field of definition
containing $\F_Q$.

Mark the places of weight two or four. For consecutive marked
places, cyclically, form the interval of steps starting at the first
and ending just before the second. Its end weight is the weight
at the second place. A unique marked place gives one whole period.
For an interval $I$ of length $l$ starting at $c$, put
$D_i(I)=\sum_{j=0}^{l-1}p^j d_{i,c+j}$.

\begin{introtheorem}[The interval criterion]\label{A}
In every characteristic contact requires the following conditions
on each interval and every $i=1,\ldots,6$:
\[
\begin{array}{c|c}
 \text{start and end weights}&\text{condition}\\ \hline
 2\longrightarrow4&D_i(I)>0\\
 4\longrightarrow2&D_i(I)<p^l-1 .
\end{array}
\]
For $p\le31$, these conditions are sufficient for generic contact.
At any prime they suffice if every change of mark either has
no interior three, or has a unique interior three and satisfies
all six conditions already on the prefix ending there. For this
prefix use the same inequalities as for the whole change, with
the prefix length in place of $l$.
There are no conditions for equal end weights or if no place is marked.
\end{introtheorem}
The small-prime proof is in Sections~\ref{sec:arithmetic}--\ref{sec:certificate}.
The all-prime sufficiency assertion follows from Theorem~\ref{three}
and Proposition~\ref{initial} in Section~\ref{long}.
The small-prime proof uses a finite calculation.
The proof for arbitrary primes in Section~\ref{long} is
independent of it. The intermediate result of Theorem~\ref{B}
below works in every characteristic.

\begin{introcorollary}[Fields of definition]\label{field}
Assume generic contact. Let $l_j$ be the cyclic distances between
the marked places and $k_j$ the cyclic distances between
occurrences of three, using empty lists for absent weights.
There is contact over $\F_{Q^h}$ whenever
\[
                  6+3\sum_j(p^{l_j}-1)+\sum_j(p^{k_j}-1)<Q^h .
\]
In particular $h=2$ always suffices. For $p\ge5$, $a\ge3$
and at least two marked places, $h=1$ suffices if $a_3\ne1$.
\end{introcorollary}
See Section~\ref{sec:field} for the proof.
For the next two statements and Sections~\ref{uni}--\ref{cross}, put $d=a_2+a_4$ and $m_*=\min(a_2,a_4)$. Join successive
marked places when the interval fails its displayed digit condition.
The graph is bipartite, with the two weight classes as its parts.
An interval with equal end weights never gives an edge. Let
$\nu$ be the maximum number of edges with disjoint endpoints,
taking zero for the empty graph. Parallel edges are allowed.

\begin{introtheorem}[The entire generic polygon]\label{polygon}
In every characteristic and at every period, the generic ordered
valuations divided by $h$ are
\begin{equation}\label{adjusted}
 b,\quad b+a_3,\quad b+a_3+\delta,\quad
 b+a_3+d-\delta,\quad b+a_3+d,\quad b+2a_3+d
\end{equation}
for a single integer
\[
                         \nu\le\delta\le m_* .
\]
The lower bound on the third ordinate $3b+2a_3+\nu$ holds at
every point in general position. In particular $\nu=m_*$ gives
the generic polygon explicitly.
\end{introtheorem}
See Sections~\ref{uni}--\ref{cross}. The theorem includes all
words omitting one of the two marks. Together with
Theorem~\ref{A} it gives the entire generic polygon for
$p\le31$ when $m_*\le1$. The integer $\delta$ measures a vertical
displacement only at abscissa three. Its size is unbounded even
on words of least period $a$ at a fixed prime.
In Section~\ref{long} a larger matching number $\mu$ satisfies
$\nu\le\mu\le\delta$. We prove that every pair of integers
$1\le k\le r$ occurs as $(\nu,\delta)$ for primitive words
at every prime. In particular $\delta=\nu$ fails by an unbounded
amount even for $\nu=1$.

\begin{introtheorem}[Finite test for the displacement]\label{algorithm}
For each $1\le c\le m_*$, the inequality $\delta\ge c$ is decided
by finitely many tests for polynomial identities over $\F_p$.
One may use at most
\[
 J=1+C\,R(C+c),\qquad C=2c\,R(2c),
\]
successive periods in a test. Here $R(t)$ counts all triples of
distinct states with total height less than $t$ in a chosen
marked layer of the unbounded graph in Section~\ref{sec:arithmetic}.
In particular the bound on the number of periods depends only
on $c$. Indeed the number of states at height $e$ in
either marked layer is $\binom{e+2}{2}\binom{e+3}{2}$ by
counting compositions of $e$ and $e+1$. A height cutoff of $p(cJ+7)$ suffices.
\end{introtheorem}
The construction is in Section~\ref{uni}. It is a finiteness
bound and may be very large. The small-prime part of
Theorem~\ref{A} instead uses local ranks uniformly in the length.

\section{Proof strategy and dependencies}
The first and last slope tests are generically satisfied. The
middle test is a product of scalar polynomials over the marked
intervals. After a quotient in weight three, we follow the
smallest rational spaces containing the coefficients of the
successive products when expanded over Frobenius powers. A suffix
with a prescribed zero digit defines one functional. Vanishing of
these functionals gives an upper bound on the dimension. A
one-step calculation in a truncated polynomial ring gives the
matching lower bound, simultaneously for all prefix lengths.
\begin{center}
\begin{tikzpicture}[bx/.style={draw,rounded corners,align=center,text width=34mm,
minimum height=10mm,font=\footnotesize}, ext/.style={bx,dashed,draw=citeblue},
mn/.style={bx,thick,fill=black!6}, ar/.style={-{Stealth[length=1.7mm]}}]
\node[ext] (src) at (0,0) {Trace and polygon\\\cite{AS,L}};
\node[bx] (tr) at (4.5,0) {Middle coefficient\\Lemma~\ref{middle}};
\node[bx] (fld) at (9,0) {Field size\\Corollary~\ref{field}};
\node[bx] (red) at (0,-1.65) {Quotient\\Lemma~\ref{quot}};
\node[bx] (nec) at (4.5,-1.65) {Vanishing\\Lemma~\ref{van}};
\node[bx] (jet) at (9,-1.65) {Local ranks\\Lemma~\ref{jet}};
\node[mn] (suf) at (4.5,-3.3) {Theorems~\ref{B} and~\ref{orbit}\\All lengths};
\node[bx] (fin) at (9,-3.3) {Finite test\\Lemma~\ref{check}};
\node[mn] (main) at (4.5,-4.95) {Theorem~\ref{A}\\Interval criterion};
\draw[ar](src)--(tr);\draw[ar](tr)--(fld);\draw[ar](tr)--(red);
\draw[ar](tr)--(nec);\draw[ar](red)--(suf);\draw[ar](nec)--(suf);
\draw[ar](jet)--(fin);\draw[ar](suf)--(main);\draw[ar](fin)--(main);
\end{tikzpicture}
\end{center}
The dashed box records prior results and methods. Heavy borders
identify the local reductions and the resulting criterion.
For the all-prime results the argument branches off earlier.
Section~\ref{uni} uses the unbounded determinant, an integral
lattice estimate and a conic specialization. Section~\ref{cross}
uses these results with the vanishing argument of
Lemma~\ref{necessity}. Neither section requires the finite
rank computation.

\section{The transfer and the middle coefficient}\label{sec:arithmetic}
\subsection{The carry graph}
For a nonnegative vector or table write $|\,\cdot\,|$ for its sum.
The vertices of layer $c$ are integer pairs $(u,v)$ satisfying
\[
 1\le u_i\le m+1,\qquad 0\le v_j\le n,\qquad
 |u|-|v|=w_c,\qquad H_c(u,v)=|v|-b_c .
\]
Here the last equality defines the nonnegative height.
Each table $A$ with entries in
$\{0,\ldots,p-1\}$ gives an edge from $(u,v)$ to $(u',v')$
in the next layer if
\begin{equation}\label{margins}
 \sum_j A_{ij}=p u'_i-u_i-d_{i,c},\qquad
 \sum_i A_{ij}=p v'_j-v_j+d_{n+j,c}.
\end{equation}
Its cost is the target height. For each nonempty closed walk $W$
write $e(W)$ for its total cost.
Temporarily remove the upper bounds on states and table entries.
Continue to require $u_i>0$, $v_j\ge0$. A word of $s$ periods has
length $f=as$, where unsubscripted $f$ always denotes the length in this section. Put $D=p^f-1$ and $N_i'=D\theta_i$. Write
$E=\sum_{c=0}^{f-1}p^c A_c$. Here and in extended periods all
character data repeat.
\begin{lemma}\label{prune}
A nonnegative table sequence determines a unique closed walk
with these labels precisely if
\[
 N_i'+\sum_j E_{ij}\equiv0,\qquad
 -N_{n+j}'+\sum_i E_{ij}\equiv0\pmod D .
\]
On such a walk
\begin{equation}\label{cost}
 \sum_c |A_c|=s\sum_{j=1}^m\sum_{c<a}d_{n+j,c}
                    +(p-1)(sb+e(W)).
\end{equation}
Every walk minimizing cost at its length has only digit entries
and satisfies the finite state bounds.
\end{lemma}
\begin{proof}
The congruences follow by telescoping \eqref{margins}. Conversely
divide the two displayed left sides by $D$ to get $u_{i,0}$ and
$v_{j,0}$. They are positive and nonnegative respectively because
$0<N_i'<D$. Rotating the tables and digits preserves the
congruences by multiplying by $p^{-1}$ modulo $D$. Each rotated
quotient is forced and consecutive quotients satisfy
\eqref{margins}. The sum of the row equations minus that of the
column equations yields $p\delta_{c+1}=\delta_c$ for
$\delta_c=|u_c|-|v_c|-w_c$. Periodicity forces zero. Summing
the column equations now yields \eqref{cost}.
If any entry is at least $p$, subtract $p$ there and add one at
the same cell of the next layer cyclically. The congruences
survive and the cost drops by one. For digit tables $E_{ij}\le D$
and the rotated quotients are bounded as claimed.
\end{proof}

For later use we record the transfer in a form retaining all
heights. Let
\[
 E_p(z)=\exp\left(\sum_{i\ge0}z^{p^i}/p^i\right)=\sum_{l\ge0}\lambda_l z^l.
\]
\begin{lemma}\label{exp}
There exist $t\in p\Z_p$ with $t/p\equiv-1\bmod p$ and a unit
$\gamma_h$ independent of $M$ such that, with $s=hr$ and $f=as$,
\[
 (-1)^{n-1}p^{-sb}S_{h,r}=(1-Q^s)^{n+m-1}\gamma_h^r
 \sum_W t^{e(W)}\prod_{c=0}^{f-1}\prod_{ij}
       \lambda_{(A_c)_{ij}}[M_{ij}]^{p^c(A_c)_{ij}} .
\]
The sum is over closed walks in the unbounded graph starting in
layer zero, of length $f$ with a distinguished start. All $\lambda_l$
are integral, and $\lambda_l=1/l!$ for $0\le l<p$.
\end{lemma}
\begin{proof}
We recall the splitting-function method as in \cite{Blache}.
The logarithms of $E_p$ and
$\prod_{p\nmid k}(1-z^k)^{-\mu_{\rm Mob}(k)/k}$ agree by the
divisor sum of the M\"obius function $\mu_{\rm Mob}$. Binomial
expansion, approximating each exponent by nonnegative integers
$p$-adically, proves integrality. Below degree $p$ only $\exp(z)$
contributes. For $t=pu$ solve
\[
 1+u+\sum_{i\ge2}(pu)^{(p^i-1)/(p-1)}/p^i=0 .
\]
The coefficients of the sum tend to zero and are divisible by $p$,
so $u=-1\bmod p$ lifts by successive correction using the unit
derivative. Choose $\pi^{p-1}=t$ and put $\zeta=E_p(\pi)$.
For $y\in\F_{p^f}$,
\[
 \psi_f(y):=\zeta^{\Tr_{\F_{p^f}/\F_p}(y)}
              =\prod_{c<f} E_p(\pi [y]^{p^c}) .
\]
Indeed both $\zeta$ and the product have logarithm zero by
the equation for $u$, using cyclic permutation of the powers of
$[y]$. Their $p$th powers are one since these powers have distance
from one of valuation strictly above $1/(p-1)$, where logarithm
is injective. Comparing modulo $\pi^2$ distinguishes all the
powers of $\zeta$ and gives the trace in the product, also at $p=2$.

For $0<N<p^f-1$ put $g_f(N)=\sum_{y\ne0}[y]^{-N}\psi_f(y)$.
Orthogonality selects the exponents $l_c$ of the splitting series
with $\sum p^c l_c\equiv N\bmod p^f-1$. Carrying as above shows
the unique minimum of $\sum l_c$ is the digit sum $s_p(N)$, with
unit leading coefficient. Thus $g_f(N)/\pi^{s_p(N)}$ is a unit.
For $f=ahr$ one also has
\[
 g_f(N_i')=(-1)^{r-1}g_{ah}((Q^h-1)\theta_i)^r .
\]
For completeness use the Euler product proof of \cite[Section~3]{Conrad}.
Give a monic polynomial of degree $k>0$ over $\F_{Q^h}$ with
constant term $b_0\ne0$ the weight
$[(-1)^k b_0]^{-(Q^h-1)\theta_i}\psi_{ah}(-b_{k-1})$,
where $b_j$ denotes its coefficient of degree $j$.
The weight is multiplicative. Summing by degree gives
$1+g_{ah}((Q^h-1)\theta_i)T$, since $b_{k-1}$ varies freely
for $k>1$. In the Euler product the degree-$r$ coefficient
of $T$ times its logarithmic derivative sums the weights of
irreducibles of degrees $k\mid r$ raised to $r/k$, each counted
$k$ times. Their roots enumerate the nonzero elements of
$\F_{p^f}$ and the norm and trace give exactly $g_f(N_i')$.
Comparison proves the identity.

Expand the $j$th moving factor at $y$ as
$g_f(N_{n+j}')^{-1}\sum_{z\ne0}[z]^{-N_{n+j}'}\psi_f(zy)$.
The identity holds at zero by nontriviality. Projective summation
is torus summation divided by $p^f-1$ because of the coordinate
characters. Splitting each $\psi_f(z_j M_{ij}x_i)$ and using
orthogonality in all $x_i,z_j$ leaves the congruences of
Lemma~\ref{prune} and the factor $(p^f-1)^{n+m-1}$. Absolute
$p$-adic convergence follows from the powers of $\pi$ and finite
multiplicity at each total degree. Equation~\eqref{cost} gives
the formula with
\[
 \gamma_h=(-1)^m(t/p)^{hb}
 \prod_{j=1}^m
 \left(\frac{g_{ah}((Q^h-1)\theta_{n+j})}
 {\pi^{s_p((Q^h-1)\theta_{n+j})}}\right)^{-1}.
\]
\end{proof}

\subsection{The characteristic determinant}
First truncate the unbounded graph to heights $<N$. Each layer
then has finitely many states, and \eqref{margins} gives finitely
many tables for each edge. Form the transfer from layer zero
through $ah$ steps and back, with entries given by the sums of
the factors of Lemma~\ref{exp} on individual edges, including
$t$ to the target height. Include $\gamma_h$ once in the product.
Write $\Delta_N(T)$ for its characteristic determinant in the convention
$\det(1-TU)$. The coefficient of degree $k$ is $(-1)^k$
times the trace of the $k$th exterior power. By the formula for
minors of a product, its terms select $k$ distinct states at
every layer of this repeated graph and a bijection across each
step with a table for each matched pair. They split into closed
walks of combined length $ahk$. Terms visiting a state of height
at least $N$ vanish modulo $p^N$, so the coefficientwise limit $\Delta$ exists.

Taking logarithms over characteristic zero, Lemma~\ref{exp} gives
\begin{equation}\label{prod}
 P_h(p^{-hb}T)=
 \prod_{j=0}^{n+m-1}\Delta(Q^{hj}T)^{(-1)^j\binom{n+m-1}{j}}.
\end{equation}
Indeed the power traces converge to the same closed sums because
the matrix entries at $M$ repeat after $ah$ steps. Expanding
$(1-Q^{hr})^{n+m-1}$ gives the exponents displayed.

\subsection{Attaining the first trace bound}
Write $u=\one+x$ at each layer, with $\one$ the vector of ones. At height zero
$|x|=(w_c-n)_+=k_c$ and $|v|=b_c$. Given a target $(x',v')$,
nonnegative margins require
\[
 x_i\le p-1-d_{i,c}+p x'_i,\qquad
 v_j\le d_{n+j,c}+p v'_j.
\]
The two total capacities minus the required totals are equal
by $\sum_i d_{i,c}=p w_{c+1}-w_c$. They are nonnegative because
at least one of $k_c,b_c$ vanishes. Fill each list greedily in
increasing coordinate order to the required total. This defines
a backward map between all height-zero compositions, provisionally
dropping the finite upper bounds.

Order the compositions of a fixed total by their prefix sums,
taking product order on $(x,v)$. The map is monotone because each
new prefix is the minimum of the required total and its capacity
prefix. The full backward circuit is therefore a monotone
self-map of a finite partially ordered set with a least element
(all mass in each final coordinate). Iteration from that element
is increasing and stabilizes at a fixed point.
Choose the resulting cyclic states. Each step has nonnegative
margins of equal total, so a table exists by taking intersections
of consecutive intervals for the row and column sums. If $x'=0$
each row sum is at most $p-1$, and otherwise $v'=0$ and each
column sum is at most $p-1$. These are digit tables, and
Lemma~\ref{prune} gives the finite state bounds. The one-period
walk has cost zero.

Consequently after dividing $S_{1,1}$ by $p^b$ we have
a nonzero residue polynomial up to a unit scalar. Indeed only
zero-cost walks survive. Their entries are digits, so their total
exponent tables distinguish the walks by Lemma~\ref{prune}, and
the factorial coefficients in Lemma~\ref{exp} are units.
When $a_3>0$, rotate to weight three. The zero-height space
there has dimension one. Thus the polynomial for $h$ periods
is a product of the successive $Q$-powers of the one-period
polynomial. In particular on a nonempty open the first trace
attains the bound $hb$ over every field of definition.
A rotation merely conjugates all character values by a common
Frobenius automorphism and hence preserves the valuation.
\subsection{The polygon in general position}
Suppose $n=m=3$ and the arrangement is in general position.
We detail the polygon argument to separate it from the attainment
of the first trace. The degree is six by \cite[Theorem~4.7]{AS},
since the Euler characteristic of the complement $U$ is
$3-6\cdot2+\binom62=6$. For the inverse characters use
$N_i^*=L-N_i$, $w_c^*=6-w_c$ and $d_{i,c}^*=p-1-d_{i,c}$.
If $x_1\le\cdots\le x_6$ are reciprocal-root valuations divided
by $h$, then
\[
                          x_i^*=2a-x_{7-i}.
\]

The duality argument of \cite[\S7]{L} specializes as follows.
Choose an auxiliary prime $\ell\ne p$.
The finite Kummer cover on $U$ taking $(Q-1)$st roots of
$\prod f_i^{(Q-1)\theta_i}$ in the line bundle of degree
$\sum\theta_i$ gives a rank-one character sheaf $\mathcal L$.
Choose the character summand with trace the displayed summand in
$S_{h,r}$. This is possible since raising a chosen root to the
$(Q^{hr}-1)$st power in a local trivialization gives precisely the product with exponents
$(Q^{hr}-1)\theta_i$. Its dual is the inverse system.
For $j:U\hookrightarrow\PP^2$ the map
$j_!\mathcal L\to Rj_*\mathcal L$ is an isomorphism.
In fact the local coordinates at a boundary point give one or
two punctured factors, up to adjoining roots of units by an
\'etale cover. On each punctured factor the nontrivial character
has zero derived stalk at the missing origin. On the covering
punctured trait the only cohomology is the constant group in
degree zero and the one-dimensional Tate twist in degree one
by localization for a smooth point. The deck group fixes the
point and its divisor class, acting trivially on both groups.
The nontrivial summand thus vanishes, and the product formula
gives the assertion at a crossing as well.

The complement is affine, being the principal projective open
defined by the product of the six forms. Affine vanishing
\cite{aff} on the cover gives vanishing above degree two for
ordinary cohomology of both systems, by passage to $\ell$-adic
coefficients and taking character summands. Clean extension
identifies ordinary and compactly supported cohomology.
Poincar\'e duality \cite[Theorem 24.1]{milne}, applied first at
finite coefficients and then by passage to the limit, gives
vanishing below degree two. It pairs the two middle groups into
the twist of weight four on which geometric Frobenius acts by
$Q^{2h}$. The trace formula \cite{trace} identifies their determinants
with $P_h$ and $P_h^*$, establishing the reflection.

\begin{lemma}\label{middle}
If some weight is even, contact requires
$v_p([T^3]P_h)=h(3b+2a_3)$.
Generic contact is equivalent to nonvanishing of the polynomial
for this coefficient at the bound. With no even weight, generic
contact always holds.
\end{lemma}
\begin{proof}
The height-zero cardinalities $r_c$ in weights $1,2,3,4,5$
are respectively $6,3,1,3,6$, by counting the compositions
at height zero. The determinant expansion above selects $k$ distinct states per layer, hence
at least $(k-r_c)_+$ positive heights. In \eqref{prod} all factors
after the one at $j=0$ contribute valuation at least $ah$ per unit
degree, even for negative exponents. Since
$\mathcal D(k)=\sum_c(k-r_c)_+$ increases by at most $a$ per
step, we have
\[
              \vp([T^k]P_h)\ge h(kb+\mathcal D(k)).
\]
The right side is convex through six. By the lower convex hull
property this bounds $\sum_{i\le k}x_i$ from below by
$kb+\mathcal D(k)$, precisely the target partial sum in
\eqref{target} for $k\le5$. At six this also holds if $a_3=0$.

For $a_3=0$ we already have the lower bound at six. Applied to the
inverse, it gives the matching upper bound by reflection. The only
possible interior break then occurs at three. If $a_3>0$, apply
the first trace argument to the word and its inverse on the
intersection of the two nonempty opens. The first coefficient
is minus the trace, so the first valuation is $b$ and the last
$2a-b^*$ after normalization. Adding the last valuation
to the bound at five gives the target lower bound for the sum of
all six. Applying the same calculation to the inverse and
reflecting gives the upper bound. Hence the two outer vertices
at one and five and the endpoint are attained. In both cases only the middle
vertex at three can still be required. If $a_2+a_4>0$ this is a
strict break and exact valuation of the third coefficient is
necessary by uniqueness of the minimizing three roots at a strict
break. It is sufficient because each intervening segment is
forced by convexity and the lower bounds. Without weights two
and four no further test is needed. The argument is pointwise
whenever both extreme equalities hold.

For clarity, the middle condition still gives a polynomial test.
Rotate to $w_0\in\{2,4\}$, permuting the digits cyclically.
This replaces all character values by the same Frobenius
conjugation and preserves valuations. In degree three positive shifts
in \eqref{prod} vanish after reduction at the bound, since
$\mathcal D(3)-\mathcal D(2)=a_3<a$. At each layer take the
three-element state subsets of minimum total height. At weight
three these consist of the unique zero and two height-one states.
At other weights take three height-zero states. For each pair of
successive subsets form the determinant of the $3$ by $3$ step
matrix with entries
\[
 \sum_{A\ \mathrm{satisfying}\ \eqref{margins}}
                X^A\prod_{ij}\bar\lambda_{A_{ij}},
\]
using the unbounded tables of Lemma~\ref{exp}. Order states
lexicographically. Multiply the resulting matrices of minors,
twisting $X$ by $p^c$ at step $c$ and acting on columns.
The initial and terminal dimensions are one. By the determinant
expansion the resulting scalar, up to a nonzero factor, gives
the normalized coefficient for one period. For $h$ periods one
multiplies the $h$ successive $Q$-powers of that scalar.
Generic equality is therefore precisely nonvanishing of this
polynomial.

\end{proof}

\subsection{Constancy of the endpoint}
In fact the total valuation agrees with the comparison total
at \emph{every} point. We prove the family argument explicitly,
since it allows us to dispense with a symmetry assumption for
cyclic covers. Denote the general-position open of matrices by
$S$ over $\F_Q$. In $\PP^5_S$ use the equations
\[
              y_{3+j}^{L}=\sum_{i=1}^3 M_{ij}y_i^L
                   \qquad(1\le j\le3).
\]
This family is projective and smooth of relative dimension two.
The coordinate power map to the plane of the six forms is finite
and surjective. At most two $y_i$ vanish at any point. Every
three columns of the relation matrix $(-M^{\rm t}\mid I_3)$ are
independent by the minor conditions, so the relative Jacobian
has full rank since $p\nmid L$.

The group $\mu_L^6/\mu_L$ acts by coordinate scaling, with
diagonal subgroup divided out. Take the character summand with
exponents $N_i$, choosing the action convention as in the
construction of $\mathcal L$ above. Its restriction to the
complement of the six lines is the given character sheaf. Indeed
the product of the chosen roots to powers $N_i$ is a root for
that construction, up to the relevant projective trivialization.
There is no boundary stalk. At a zero coordinate its scale group
fixes the whole geometric fiber of the finite map, and acts
nontrivially in the character. The finite direct image has no
higher terms by proper base change. Thus the summand in degree
two of the smooth projective cohomology realizes the compactly
supported group above. By proper smooth base change
\cite[Theorem~20.2]{milne}, passing to $\ell$-adic coefficients
and projecting, these groups form a lisse sheaf over $S$.

Its determinant character has finite geometric image. To see this
take a finite coefficient extension of $\mathbb Q_\ell$. A fixed
positive power of the determinant lies in a sufficiently small
group of principal units for the logarithm to be injective, since
the image is compact. The logarithm on the geometric fundamental
group is then an additive homomorphism invariant under Frobenius.
There is no nonzero such homomorphism. Indeed the geometric
coordinate ring is a localization of a polynomial ring at the
product of all minors. It is factorial with trivial Picard group,
and units modulo constants freely generated by the distinct
irreducible factors of that product. Kummer theory \cite{Kum}
identifies $H^1(S_{\overline{\F}_p},\Z_\ell(1))$ with the
$\ell$-adic completion of this group of units modulo constants.
Frobenius permutes the generators, so some positive power acts
trivially on the twisted group and by a nontrivial power of $Q$
or its inverse on the untwisted group. The latter has no fixed
vectors even after coefficient extension. This proves finiteness.

Consequently some fixed power of the determinant factors through
the constant-field Galois group. At any two points the determinant
values raised to the degrees of the respective other points
therefore differ by a root of unity. These values are algebraic
by the trace formula, so their valuations divided by the field
degrees coincide also at our chosen $p$-adic place. Applying
Lemma~\ref{middle} on the extreme open identifies this common
value with the total in \eqref{target}. The argument for
constancy works identically with any number of coordinate and
moving forms in general position, replacing the relation matrix
and the middle dimension accordingly, provided all characters
are nontrivial and their product is trivial.

\section{Intervals and the quotient at weight three}\label{sec:quotient}
Throughout this section we also use abstract intervals with any
digits in $[0,p-1]$ satisfying $\sum_i d_i=pw'-w$ on each step.
There is no need to complete an interval to a character word
to define its matrix. Write $F(X)$ for the step matrix before
taking minors in Lemma~\ref{middle}. The matrix $W(X)$ of order-three
minors there acts from the indicated source triples to the target
triples. At weights $1,2,3,4,5$ the numbers of triples are
$20,1,36,1,20$. Indeed weight three uses the unique state of
height zero and a pair from the nine states of height one.
Write $[p^j]$ on a matrix for entrywise $p^j$-th powering.

For a marked interval of length $l$ the product
\[
                 W_{l-1}^{[p^{l-1}]}\cdots W_1^{[p]}W_0
\]
is a scalar. Thus a word with marks has generic contact precisely
when every such scalar is nonzero as a polynomial. Twists of
individual intervals may be omitted when testing for zero.
For rank calculations we normalize the first row and first column
of $X$ to ones and work over
$K=\F_p(X_{22},X_{23},X_{32},X_{33})$.
This loses no information. Indeed the row and column sums of
the exponent in any entry of a twisted product of minors are
fixed by the initial and final triples. For each of the three
matches the margins telescope with powers $p^j$ and all internal
states occur equally often as a source and a target. Thus row and
column scalings multiply each scalar by a fixed monomial in the
scalings. Alternatively the other four exponents determine all the
first-row and first-column exponents. Every general-position matrix
admits the normalization.

Complementing all digits and interchanging the two triples of
line labels sends $w$ to $6-w$. Transpose the tables and replace
$(u,v)$ by $(\one+v,u-\one)$. The two margins and the height
then transform as required, so after transposing the variables
the interval scalar is unchanged up to order signs. We may
therefore start the interval at weight two.

\begin{lemma}\label{necessity}
An interval from two to four with a missing digit label, meaning a
label with all digits zero throughout, prevents contact for every
general-position arrangement of any completed character word.
\end{lemma}
\begin{proof}
Take the missing label among the three moving forms, say in
column $j$. One of the three initial states has $v_j=1$. At the
end every state has $v_j=0$. Following the matched states from
that initial state, the sum of the $j$th column margins with
weights $p^c$ would be $D_{3+j}(I)-1=-1$. This is impossible,
so the required coefficient vanishes. We may indeed choose any
three lines as axes, since the arrangement is in general position.
A change of coordinates permutes the projective points and
multiplication of a form by a nonzero constant scales the
summands at extension degree $r$ by a fixed unit to power $r$.
Thus the reciprocal roots are scaled by a unit. The middle test
is required by Lemma~\ref{middle}.
\end{proof}
This proves the necessity in Theorem~\ref{A}, also for the reverse
change by the complementary rule.

\subsection{Removing the scaling directions}
At weight three write $e_0$ for the height-zero basis vector and
$e_{ij}$ for the vector of state $(\one+\e_i,\e_j)$, where
$\e_i$ denotes the usual coordinate vector. We use a local basis
order with $e_0$ first. Identify the span of the other nine
vectors with $3$ by $3$ matrices. In this space let $G(X)$
be the span of the six vectors
\[
        \sum_j X_{ij}e_{ij}\quad (1\le i\le3),\qquad
        \sum_i X_{ij}e_{ij}\quad (1\le j\le3).
\]
The space has dimension five since a row-plus-column family
of constants vanishes precisely when the two constant lists
are opposite. For a matrix $Y$ put
\[
      (P_XY)_{ij}=Y_{ij}+X_{ij}(Y_{11}-Y_{i1}-Y_{1j}),
                          \qquad 2\le i,j\le3.
\]
Its kernel is $G(X)$ by direct substitution and surjectivity.
Extend this projection by fixing $e_0$.

\begin{lemma}\label{quot}
In every marked interval one may use only $e_0$ and the four
$e_{ij}$ with $i,j\ge2$ at weight three. On arrival project
the rows of $F$ by $P_{X^{[p]}}$ and on departure keep just
these five columns. Take minors after these operations, still
requiring $e_0$ in the triples. The scalar is unchanged up to
the basis ordering. The resulting dimensions at weights
$1,2,3,4,5$ are $20,1,6,1,20$.
\end{lemma}
\begin{proof}
It suffices to check that after the target projection, whenever
required, $F$ sends each source scaling direction to a multiple
of the image of $e_0$. Then any triple containing $e_0$ and a
scaling direction dies. This gives precisely the desired
factorization on the exterior spaces, since at an internal
weight three the kernel is spanned by
$e_0\wedge g\wedge y$ with $g\in G(X)$.

For fixed target state write $R_i=pu'_i-1-d_i$ and
$C_j=pv'_j+d_{3+j}$. Denote the sum of table monomials with
these margins and the Artin--Hasse coefficients by $T(R,C)$,
zero if a margin is negative. It is the entry in column $e_0$.
The column $e_{ij}$ uses margins $R-\e_i,C-\e_j$.
For every allowed target either all rows or all columns have
margin at most $p-1$, except at a height-one target at weight
three where one row and one column can reach $2p-1$.
In particular every entry is below $p^2$. The logarithmic
derivative of $E_p$ gives
$t\lambda_t=\lambda_{t-1}+\lambda_{t-p}$ for $t<p^2$, with
negative subscripts meaning zero. Summing this identity over a
row, after shifting the table entry by one or by $p$, gives
\[
 \sum_j X_{ij}T(R-\e_i,C-\e_j)
 =R_iT(R,C)-\sum_j X_{ij}^p T(R-p\e_i,C-p\e_j).
\]
The first term has scalar $-1-d_i$ in the residue field.
The correction can occur only at target $e_{ij}$ for the indicated
indices, and the remaining margins there are exactly those for
the height-zero target and source. Thus the whole correction lies
in $G(X^{[p]})$ on the target and disappears. The column calculation
gives the scalar $d_{3+j}$ and a column scaling correction by
the same argument. The projected rows therefore see every source
scaling direction as claimed. Twisting projections along the
interval proves the result.
\end{proof}

\section{A sufficient local rank certificate}\label{sec:local}
Write $W_{uv,d}$ for the compressed matrix in Lemma~\ref{quot},
where now $u,v$ as subscripts denote weights, and $d$ is one
six-digit list. Let $m_w$ be the compressed dimension at $w$.
The next construction uses only intervals starting at two,
with odd interior weights. At each internal stage let $Z$ be
the subset of labels missing so far. Initially all six labels
are missing, and after a step with digits $d$ the new set is
\[
                       Z'=Z\cap\{i:d_i=0\}.
\]
At weight three at most two labels are missing. Indeed the
first entry to three has predecessor one or two, with digit sum
at least $3p-2$, unless five has already occurred. On the first
entry to five the sum is at least $5p-3>5(p-1)$, clearing every
missing label. In characteristic two, five is unreachable from
two through odd weights because a step into five from any of
one, two, three has digit sum exceeding six.

\subsection{Six rows from test suffixes}
For label $j$ and step $u\to v$ in $\{1\to3,3\to4\}$ set digit $j$
to zero and fill the other five digits in increasing label order,
at each position taking the largest possible digit until the
total $pv-u$ is reached. The capacity is sufficient because
$3p-1,4p-3\le5(p-1)$. Let $B_{3,j}$ be the row $W_{34,d}$ from
this prescription and let $B_{1,j}=B_{3,j}^{[p]} W_{13,d}$
using the other prescription. Both are interval suffixes to four
missing label $j$.

A local certificate requires the six rows at each of $w=1,3$
to be independent over $K$. Complete them to invertible matrices
$C_w$ with those first six rows in label order. For the other
weights take $C_w=1$ as an identity matrix of the indicated size.
Use the step
\begin{equation}\label{trans}
                 H=C_v^{[p]}W_{uv,d}C_u^{-1}.
\end{equation}
These changes telescope over a twisted product. We additionally
require the direct scalars $2\to2$ and the direct scalars
$2\to4$ with all digits positive to be nonzero. These conditions
will themselves follow from the rank tests below.

\begin{lemma}\label{van}
Under these local requirements the following coordinate
vanishings hold for the column produced from the initial weight
two by any nonempty prefix. At weights one and three its
coordinates indexed by $Z$ vanish. At weight four the scalar
vanishes if $Z$ is nonempty.
\end{lemma}
\begin{proof}
For a missing label $j$ append its prescribed suffix, with the
correct twists, when the prefix ends at one or three. This
reads exactly coordinate $j$ in the transformed column. In each
case we now have an interval from two to four missing $j$.

Complete it by three $4\to4$ steps, putting zeros on a different
disjoint pair of labels in each step and $p-1$ on the rest.
Then append $4\to2$ with digits $(p-2,p-2,0,0,0,0)$.
All these steps have the required sums and their scalars are
nonzero by complementing and using the direct requirements.
Every label now has both a zero and a positive digit, so each
full exponent is strictly between zero and $p^a-1$ for the
resulting length $a$. The prescribed weights agree with the
actual ones by telescoping the digit sums starting at each
position. This produces a valid character word.

By Lemma~\ref{necessity} no arrangement in general position can
have contact. Hence by Lemma~\ref{middle} the product of interval
scalars is identically zero. All factors belonging to the added
steps are nonzero, so the original two-to-four interval scalar
vanishes, as asserted. This argument avoids assuming that a bare
interval with omitted labels comes from a nontrivial character
tuple by itself.
\end{proof}

\subsection{Frobenius coefficient spaces}
Write $x$ for the four free entries of $X$. Every vector $f$ over
$K$ has a unique expansion
\[
 f=\sum_{0\le e_i<p^l} x^e f_e^{[p^l]}.
\]
Indeed the indicated monomials are a basis over $K^{p^l}$ by
grouping exponents in polynomials and clearing denominators by
a $p^l$-th power. Denote the $K$-span of $f_e$ by $V_l(f)$.
For $l=0$ this is the line generated by $f$ if $f\ne0$.
If $f$ is a prefix of length $l$ and $H$ is the next step,
\begin{equation}\label{recur}
 V_{l+1}(H^{[p^l]}f)=
            \sum_{z\in\mathcal B} V_1(Hz)
\end{equation}
for any basis $\mathcal B$ of $V_l(f)$. First use all the $f_e$
as generators. Expanding $Hf_e$ gives distinct combined indices
$e+p^l e'$, proving the formula for that list. Replacing the list
by any spanning set is allowed because multiplication by a rational
scalar combines reduced coefficient vectors linearly over $K$.
In detail, multiply the two expansions, reducing each exponent
modulo $p$ and taking the excess monomial out as a $p$th power.
Applying the inclusion in both directions proves equality.

\begin{theorem}[Local criterion for all lengths]\label{B}
For a fixed prime, suppose the six rows at each of one and three
are independent. For each $u\in\{2,1,3,5\}$, $v\in\{1,\ldots,5\}$,
and digit tuple of sum $pv-u$, use \eqref{trans}. Omit source
five when $p=2$. Take the following sets $Z$ at the source:
all labels at two, every subset at one, all subsets of size at
most two at three and the empty set at five.
Delete columns indexed by $Z$ at sources one and three only.
For the remaining columns $h_j$ require
\[
 \dim_K\sum_j V_1(h_j)\ \ge\
 \begin{cases}
 m_v-|Z'|&v=1,3,\\
 0&v=4,\ Z'\ne\varnothing,\\
 m_v&\text{otherwise}.
 \end{cases}
\]
Then the interval criterion of Theorem~\ref{A} is sufficient for
generic contact for all lengths in this characteristic.
\end{theorem}
\begin{proof}
The scalar tests stated before Lemma~\ref{van} are among these
rank requirements, since a scalar generates rank one exactly
when nonzero. Start with $f=1$ at two. We claim that at each
internal weight the coefficient space is the whole coordinate
space with coordinates indexed by $Z$ removed at one or three,
and the full space at five. Induct by \eqref{recur}, taking the
standard basis of the preceding coordinate space.
Lemma~\ref{van} gives the inclusion into the claimed target space
because zero coordinates have zero coefficient vectors. The rank
requirement gives the reverse inclusion by dimension. At the
terminal mark we get a nonzero scalar exactly when the required
digits have occurred, with no condition on a return to two.
Complementation handles intervals starting at four. Taking all
intervals and using Lemma~\ref{middle} finishes the proof.
\end{proof}

\subsection{Recovering prefix ranks from complete periods}
One cannot simply permute the six digits of a local matrix.
The three moving forms in the splitting expansion were singled
out, and even the suffix bases depend on the order of the labels.
Instead we compare prefixes by appending every one-step return.
Here the \emph{rank} of a prefix column $f$ of length $l$ means
$\dim_K V_l(f)$. Equivalently this is the dimension over $K^{p^l}$
of the span of its scalar entries. Indeed expand the entries in
the monomial basis over $K^{p^l}$ and compare column and row rank,
using Frobenius to identify $K$ with $K^{p^l}$. Thus a common
nonzero scalar in $K$, a change of coordinates over $K^{p^l}$,
or a field automorphism of $K$ preserves rank. In particular
the prefix computed with $H$ has the same rank as that computed
with $W$, since the change at its endpoint is $C_u^{[p^l]}$.

For a permutation $\sigma$ of the six labels let $(\sigma d)_{\sigma i}=d_i$.
Reorder the forms in the same way, choosing the new first three
as axes and normalizing the new matrix. This gives a rational
map $X\mapsto X^\sigma$ on the four free entries, over $\F_p$.
Indeed one inverts a nonsingular triple and divides rows and
columns by nonzero entries. The normalized matrix is unique,
since diagonal rescalings preserving the row and column of ones
act trivially. The inverse permutation therefore gives the inverse
rational map. Choose a representing linear change of variables
over $K$, from old to new coordinates, denoted by $A$. With the
forms of $X^\sigma$ denoted by $f'_i$ we have
$f'_{\sigma i}(A\eta)=c_i f_i(\eta)$ for homogeneous coordinates $\eta$ and $c_i\in K^\times$.
Define the nonzero factor
\[
 J_\sigma(d)=\prod_{i=1}^6 c_i^{3d_i}
          \prod_{j=4}^6\left(\frac{d_j!}{(\sigma d)_j!}\right)^3 .
\]

\begin{lemma}\label{closed}
Write $R(D)$ for the compressed scalar of a complete admissible
period $D=(d_0,\ldots,d_{a-1})$ starting at two, where $d_c$ is
the entire digit list. Use the same basis orders on closing the
cycle. On general-position points of $\F_{p^a}$ where the
coordinate change is defined, one has
\[
 R(\sigma D)(X^\sigma)= R(D)(X)
                       \prod_{c=0}^{a-1}J_\sigma(d_c)^{p^c}.
\]
\end{lemma}
\begin{proof}
The character sums $S_{1,r}$ change by
$(\prod_i[c_i]^{N_i})^r$, by the geometric series formula for
the exponent and the bijection of projective points. The degree
three coefficient therefore changes by $(\prod_i[c_i]^{N_i})^3$.
By the proof of Lemma~\ref{exp} the reduction of
$g_a(N_i)/\pi^{s_p(N_i)}$ is $-\prod_c(d_{i,c}!)^{-1}$, the
minus sign coming from $p^a-1$ in orthogonality. Thus $\gamma_1$
reduces to $(-1)^b\prod_c\prod_{j=4}^6 d_{j,c}!$.
By the determinant calculation of Lemma~\ref{middle},
$[T^3]P_1$ divided by $p^{3b+2a_3}$ reduces to
\[
             -(-1)^{3b}R(D)\prod_c\prod_{j=4}^6(d_{j,c}!)^3 .
\]
Indeed the additional factor $(t/p)^{2a_3}$ reduces to one.
Basis reordering signs cancel around the cycle, and the quotient
is the identity at the anchor. The weights are unchanged.
Comparing both reductions gives the formula even at zeros.
\end{proof}

\begin{lemma}[Invariance after completion]\label{ranks}
Let $p\ge5$. Assume that a direct return $B$ from two to two
whose digits are all strictly between zero and $p-1$ has
nonzero scalar. For each $u=1,3,5$ assume all the one-step
rows $W_{u2,d}$ together span $K^{m_u}$ in the row convention.
Assume also that at least one direct step from four to two has
nonzero scalar. Then every abstract prefix starting at two has
the same rank as its relabeling by any $\sigma$.
\end{lemma}
\begin{proof}
Fix $\sigma$ and use primes on expressions for relabeled digits
evaluated at $X^\sigma$. The scalar $R(B)'$ is nonzero over $K$.
Indeed append $t$ copies of $B$ to the empty prefix. This is an
admissible period for every $t\ge1$. Each exponent is strictly
between zero and $p^t-1$, and the edge sums telescope starting
at each place to give exactly the prescribed weights. At points
of $\F_{p^t}$ away from the zeros of $R(B)$ and the exceptional
locus of the coordinate change, Lemma~\ref{closed} gives a nonzero
product of the twists of $R(B)'$. Such points exist for large $t$.

Let the prefix have length $l$, terminal weight $u$ and column
$f$. For every digit list on an edge $u\to2$ put
\[
            Y_d=W_{u2,d}^{[p^l]}f,\qquad
            Z_d=(W_{u2,d}')^{[p^l]}f'/J_\sigma(d)^{p^l}.
\]
At $u=2$ take just the empty suffix with row and factor one.
Close by the chosen suffix and then $t$ copies of $B$. Again
the digits of $B$ guarantee admissibility and telescoping gives
the weights, irrespective of the prefix or suffix. On the
common open where $R(B),R(B)'$ and all change factors are defined
and nonzero, take points over $\F_{p^{l+s+t}}$, where $s$ is the
common suffix length. Lemma~\ref{closed} makes $Y$ and $Z$
proportional by a nonzero scalar independent of $d$, since the
prefix and padding factors are common. The scalar may vary
with $t$ and the point. The union of the point sets as $t$ varies
contains every geometric point of the open, by taking a multiple
of its field degree. Hence all cross products vanish over $K$,
and either both vectors vanish identically or neither does.
Consequently their entries span spaces of the same dimension
over $K^{p^l}$.

The rows before twisting have full rank by hypothesis for odd
$u$, trivially at two and by the last hypothesis at four.
The primed matrices have the same property since the relabeling
permutes the complete suffix list and acts by an automorphism
of $K$. Twisting and dividing by the stated $p^l$-th powers
preserve full column rank over $K^{p^l}$. A left inverse over
that field therefore recovers the entries of each prefix from
the respective vector. This proves the assertion.
\end{proof}

\begin{theorem}[One digit list per orbit]\label{orbit}
For $p\ge5$, assume the two sets of six independent rows of
Theorem~\ref{B} and the odd-weight suffix spanning hypotheses
of Lemma~\ref{ranks}. To deduce sufficiency of the interval
criterion for all lengths, it suffices to check the inequalities of
Theorem~\ref{B} on one representative of each orbit of digit
lists under the symmetric group on six letters, retaining
\emph{all} the prescribed masks for that representative.
\end{theorem}
\begin{proof}
The representative of $(1,1,1,1,p-3,p-3)$ supplies $B$.
A positive list for $2\to4$ exists, for instance the complement
of $(p-2,p-2,0,0,0,0)$. Its representative has nonzero scalar.
Complementation with transposition supplies a nonzero $4\to2$
scalar. Thus Lemma~\ref{ranks} applies. For single steps into
two or four it implies all direct nonvanishing requirements
preceding Lemma~\ref{van}.

Induct simultaneously on all prefixes of a fixed length with
odd internal weights, starting with the empty one. Relabel the
whole prefix so that its \emph{last} list is the chosen
representative. The preceding prefix in this new order already
has exactly the claimed coordinate space by induction. Its
missing labels give one of the tested masks. Formula~\eqref{recur}
gives the required lower bound in this order, and
Lemma~\ref{ranks} transports the dimension back. The required
dimension depends only on the cardinality of the updated set,
which is unchanged by simultaneous relabeling. Lemma~\ref{van}
in the original order supplies containment in the desired
coordinate space, proving equality. The conclusion follows as
in Theorem~\ref{B}. The argument does not assert equivariance
of individual matrices or of masks that never occur in a prefix.
\end{proof}

\section{The finite calculation}\label{sec:certificate}
Let $x=(X_{22},X_{23},X_{32},X_{33})$. For a finite extension
$k/\F_p$ and $\xi=(\xi_1,\ldots,\xi_4)\in(k^\times)^4$ use
\[
 \mathcal J=k[y_1,y_2,y_3,y_4]/
       (y_1^p,\ldots,y_4^p,(y_1,\ldots,y_4)^4).
\]
Substitute $x_i=\xi_i(1+y_i)$. The constant term decides invertibility
in $\mathcal J$. In particular, entrywise $p$th powers are constants.
The retained monomials are called jets below.

\begin{lemma}\label{jet}
For columns $h_j$ regular at $\xi$, the rank over $k$ of the matrix
whose columns are all jet coefficients of the $h_j$ is a lower
bound for $\dim_K\sum_j V_1(h_j)$.
\end{lemma}
\begin{proof}
Use a common polynomial denominator $b(x)$ over $\F_p$ with
$b(\xi)\ne0$. Multiply all columns by $b^p$, which becomes the
nonzero scalar $b(\xi)^p$ in the calculation. For polynomial columns
group monomials by their four exponents modulo $p$ to get the
expansion in the preceding section with polynomial coefficient
vectors. In the truncated ring every such vector raised to the
$p$th power becomes its constant value at $\xi$ raised to the
$p$th power. Each jet column is therefore a linear combination
of these specialized vectors after Frobenius. The specialization
rank cannot exceed the rational rank by the vanishing of all
larger minors, and field Frobenius preserves rank. Multiplication
by $b^p$ preserved the original coefficient spaces.
\end{proof}

\begin{lemma}[Finite certificate]\label{check}
The hypotheses of Theorem~\ref{B} hold for $p=2,3$.
Those of Theorem~\ref{orbit} hold for $5\le p\le31$.
\end{lemma}
\begin{proof}
We give the complete finite loops, input points and results. The
accompanying program \texttt{rank.cpp} implements them. In
$k=\F_p[z]/(g)$ encode the coefficients of a polynomial in the
power basis as base-$p$ digits starting at the units place.
The point is in row order as above. The last two columns give
the number of digit lists with the weights attached and the
number of tests after including masks.
\[
\begin{array}{c|c|c|r|r}
p&g&\xi&\text{lists}&\text{tests}\\\hline
2&z^7+z+1&(58,21,21,110)&96&2\,784\\
3&z^4+z+2&(18,76,34,43)&972&21\,384\\
5&z^3+z+1&(112,94,38,52)&168&3\,696\\
7&z^2+c&(25,42,38,7)&528&11\,616\\
11&z^2+c&(25,42,38,7)&2\,912&64\,064\\
13&z^2+c&(25,42,38,7)&5\,712&125\,664\\
17&z^2+c&(25,42,38,7)&17\,556&386\,232\\
19&z^2+c&(25,42,38,7)&28\,336&623\,392\\
23&z^2+c&(25,42,38,7)&65\,520&1\,441\,440\\
29&z^2+c&(25,42,38,7)&185\,504&4\,081\,088\\
31&z^2+c&(25,42,38,7)&251\,328&5\,529\,216
\end{array}
\]
Here $c$ is the first positive integer with $-c$ a nonsquare
modulo $p$. Check field arithmetic by multiplying every pair of
representatives modulo $g$ and verifying that each nonzero
entry admits an inverse. For $i<2p$ reduce $1/i!$ plus
$1/(p(i-p)!)$ if $i\ge p$, using just the first term below $p$.
The addition precedes reduction. Equivalently use the reciprocal
factorials below $p$ and then, with $s_0$ the residue of
$(p-1)!$ in $[0,p^2)$,
\[
 \bar\lambda_p=\frac{s_0+1}{p}\bar\lambda_{p-1},\qquad
 \bar\lambda_{p+i}=(\bar\lambda_{p+i-1}+\bar\lambda_i)/i
                 \quad(1\le i<p)
\]
by the logarithmic derivative used in Lemma~\ref{quot}.
Perform the following operations in $\mathcal J$.
\begin{enumerate}
\item For the given step and pair of states use the margins of
\eqref{margins}. If any is negative put zero. Otherwise loop over
the four lower-right entries of the table between zero and their
remaining row and column capacities, in row order. These choices
force all other entries. Reject a negative corner. Add the product
of the nine $\bar\lambda$ factors times the monomial in the four
free entries, expanding $\xi_i^s(1+y_i)^s$ with the binomial
coefficients of $s\bmod p$. All table entries are below $2p$ by
the margins.
\item For each weight other than three list the compositions of
$|w-3|$ in three slots by nondecreasing slot strings in
lexicographic order. Use these for $u-\one$ above weight three
and $v$ below it, setting the other vector to zero. At three use
the five columns of Lemma~\ref{quot} starting with $e_0$, followed
by the free cells in row order. Project each arrival to three
by the formula of that lemma, using $\xi_i^p$ as the free entries
of the powered matrix. Take the triple minors in lexicographic
order. Keep only triples containing the first index at weight
three.
\item Compute the six suffix rows in each of weights three and
one, in that order. Complete each with standard rows. At each new row position
try the standard row in that position first. If it is dependent
at the constant term, take the first standard row at a free
column of the row echelon calculation instead. Here pivots
are chosen from left to right in each successive reduced row,
using the first nonzero constant term. Apply these operations to
a working copy, preserving the chosen rows in the completion. The two sets of six
rows have rank six in all eleven fields. Invert the completions
by row reduction with unit pivots. A unit $c$ in the ring has
inverse $c^{p-1}/c(0)^p$. Full rank at the constant term proves
that these completions are invertible over $K$.
\item For $p\ge5$ check the extra one-step suffix ranks by
evaluating rows at the constant term alone. For reproducibility
start the standard C++ generator \texttt{std::mt19937} at seed
$17$ once per prime. For $u=1,3,5$ successively start a fresh
row collection, keeping the generator state. For each row start
with zero digits, drawing the next generator output modulo six
as a position (counted from zero). Increment its digit unless
already $p-1$. Stop at total $2p-u$ and include $W_{u2,d}(\xi)$.
Stop that collection at full rank or $200$ rows. The resulting
ranks in each case are $20,6,20$, respectively. Exhibiting these
ranks in the specialization suffices over $K$. The generator
only orders the search for witnesses.
\item For each source and target of Theorem~\ref{B} run through
$a\ge b\ge c'\ge e\ge f\ge g'$ in $[0,p-1]$ of sum $pv-u$.
Use $(c',a,b,e,f,g')$ when $p\ge5$ and every distinct permutation
when $p<5$. Build \eqref{trans}. For each prescribed mask delete
the indicated columns. For each remaining column and each
monomial $y^\nu$ with $|\nu|\le3$ and all $\nu_i<p$, append
the coefficient vector to an ordinary matrix over $k$. Compute
its rank by field elimination and compare with the lower bound
in Theorem~\ref{B}.
\end{enumerate}
No rank is below the required bound. Lemma~\ref{jet}
proves the required inequalities. For a check on arithmetic
size, at any fixed pair of states at most one designated
table cell can reach $p$, and all are below $2p$. Thus at most
$2p^4$ lower-right blocks contribute to the jet of an entry.
Before modular reduction the accumulated product of a basis
coordinate and a binomial residue in any one slot is bounded
by $2p^4(p-1)^2<2^{31}$ throughout the table.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{A}]
Necessity follows from Lemma~\ref{necessity} and the complementary
change of labels. Theorem~\ref{B} or~\ref{orbit} applied with Lemma~\ref{check}
proves sufficiency. In particular the list of local checks does
not place any upper bound on $a$ or the distances between marks.
\end{proof}

\section{Fields of definition and examples}\label{sec:field}
\begin{proof}[Proof of Corollary~\ref{field}]
Use the unnormalized matrices of Lemma~\ref{middle} with nine
independent variables. The nonzero middle test splits into
nonzero interval polynomials. Undo the twist at the start of
each interval since this does not change vanishing. For an
interval of length $l$ let $P=p^l$. The row sums and column sums
of the monomials in its scalar are respectively
\[
 3(P-1-D_i)+P\mathbf1_{\rm end=4}-\mathbf1_{\rm start=4},\qquad
 3D_{3+j}+P\mathbf1_{\rm end=2}-\mathbf1_{\rm start=2}.
\]
Indeed at weight four the three states together have row
excess one in each row, and at weight two they have column
excess one in each column. All internal contributions telescope.
If the interval ends at two use the row bound, otherwise the
column bound. This gives individual degrees at most $3(P-1)$.

When three occurs, split the two extreme scalar tests at every
three, again restarting the powers. Each interval of length $k$
has the unique height-zero state at both ends. The row sums are
$p^k-1-D_i$ with $D_i$ formed from this new interval. For the
inverse test they are $D_i$, so the product costs at most $p^k-1$
in each variable. Each matrix entry occurs in six square minors.
Multiply all required polynomials and all these minors. The
product is nonzero and the stated inequality makes its degree
in every variable smaller than the field size. Successive
univariate interpolation gives a nonzero evaluation. The
coefficient tests of Lemma~\ref{middle} and its proof give contact.

Each distance sum is at most $Q-1$ by expanding the product of
$1+(p^l-1)$ over its distances. Thus $Q^2$ suffices if $Q\ge5$.
For $Q=3$ all six exponents are one and the sole weight
is three, giving degree bound $6+2<9$. For $Q=4$ two marked
places give a middle contribution at most $3(1+1)=6$ and
no marked place gives zero. With just one mark the unique
interval covers the full period and both ends have equal
weight. Every $D_i$ is one or two, so the stated row bound
at two or column bound at four gives at most six again.
The full degree is then at most $6+6+3<16$. For $Q=2$ no
admissible exponents exist.

With at least two distances in a list its sum is at most $p^{a-1}+p-2$:
merging distances increases the sum, and with two distances the
maximum is at lengths one and $a-1$. The expression
$6+4(p^{a-1}+p-2)$ is below $p^a$ for $p\ge5$, $a\ge3$.
This proves the last claim.
\end{proof}

\begin{example}\label{examples}
Take $p=2$ and the cyclic weights $(2,3,4)$. Use digit columns
written as six-bit strings in label order. With
$(001111,101111,000000)$ the second label is missing throughout,
so we must modify the word to keep all characters nontrivial.
Insert two steps of weight four returning to four before the
last step, with digits $111100,001111$. Now the digits are
admissible and the two-to-four interval still misses label two,
excluding contact. Change the second step to $110111$ instead.
All six labels are then hit in the upward interval and the
downward step is zero in every slot. The modified word has
generic contact. The exponent vectors before and after this
change are $(6,4,15,15,11,11)$ and $(6,6,13,15,11,11)$,
respectively, both with sum $62=2(2^5-1)$. Both words have
the same weights, so those
weights alone do not decide equality.
\end{example}

\section{Simultaneous contact for cyclic covers}\label{sec:cyclic}
A motivation for testing all characters together is the result
announced in \cite{Ord} on generic $\mu$-ordinarity of tame
abelian covers of the projective \emph{line}. The following
plane question concerns a specific polygon of character sums.
No identification with a Shimura polygon, or with the polygon
of a smooth compactification, is assumed.

Fix $s>1$ dividing $L$, with six units $t_i$ modulo $s$ summing
to zero modulo $s$. Choose positive representatives and put
$e=\sum_i t_i/s$. On the complement $U$ of the lines form the
cyclic cover $V$ given by
\[
 y^s=F,\qquad F=\prod_{i=1}^6 f_i^{t_i}/ f_1^{se}.
\]
This degree-zero quotient is a unit on $U$. The equation defines
a finite \'etale cover there, since $s$ is prime to $p$. It is
totally ramified at the generic point of each line on normalization
of the plane. Indeed the corresponding order of $F$ is prime
to $s$, so the valuation of a root has denominator $s$, forcing
both the extension degree and the ramification index to be $s$.

For $1\le j<s$ let $N_i(j)=(L/s)\langle jt_i\rangle_s$ where
the brackets denote the least nonnegative residue. Since $t_i$
is a unit all six exponents are admissible. Denote the associated
polynomial by $P_{h,j}$. With $Z_h$ the zeta function over
$\F_{Q^h}$ one has
\[
            Z_h(U,T)/Z_h(V,T)=\prod_{j=1}^{s-1}P_{h,j}(T).
\]
Indeed the number of roots above a rational point over
$\F_{Q^{hr}}$ is the sum over $0\le j<s$ of
$[F]^{j(Q^{hr}-1)/s}$. The trivial term gives the base, and
all other terms extend by zero along the deleted lines.
Taking exponential generating functions with the usual $1/r$
weights proves the identity.

For this ratio of degree $6(s-1)$ define the comparison slopes
by merging and sorting the lists \eqref{target} for these
characters. As before, divide actual valuations by $h$.
Let $\mathcal R$ consist of one index in each orbit on the nonzero
residues modulo $s$ under the two operations $j\mapsto pj$ and
$j\mapsto-j$.

\begin{theorem}\label{simultaneous}
In every prime, generic contact of the ratio implies the interval
conditions for all $j\in\mathcal R$. For primes $p\le 31$
these conditions suffice for generic contact of the ratio.
In every prime, contact at one point is equivalent to contact
there for all character representatives, and in particular
implies necessity. Whenever generic contact holds, one
arrangement attaining
it exists over $\F_{Q^h}$ if
\[
                    6+4|\mathcal R|(Q-1)<Q^h .
\]
In particular $h=3$ always suffices, and $h=2$ suffices for $a\ge3$.
\end{theorem}
\begin{proof}
By endpoint constancy each character has the prescribed total
at every point. Now let $x_i,y_i$ be actual and comparison entries
for one character, each list in increasing order. Lemma~\ref{middle}
bounds the first $k$ sums from below for $1\le k\le5$, pointwise.
Once the totals agree, the inequality
\[
 \sum_i(z-x_i)_+
   =\max_{0\le k\le6}\left(kz-\sum_{i\le k}x_i\right)
   \le \sum_i(z-y_i)_+
\]
holds for every real $z$. Merged equality implies equality for
every summand and every $z$, hence equality of the lists by
taking one-sided derivatives. The converse is immediate.

Multiplication of $j$ by $p$ is Frobenius conjugation and
negation gives the inverse pair. Both preserve contact.
Apply Theorem~\ref{A} and intersect finitely many nonempty opens
of the irreducible arrangement space. For the field bound
use the interpolation proof of Corollary~\ref{field} for all
representatives, including the minors only once. Each
representative costs at most $4(Q-1)$ per variable and
$|\mathcal R|\le Q-2$. For $Q\ge3$ we have
$6+4(Q-2)(Q-1)<Q^3$.

For the sharper assertion count the orbits. At most one nonzero
residue is its own negative. Every other orbit has even size.
Orbits of size at most two satisfy $pj=\pm j$, hence contain
at most $(p-2)+p=2p-2$ residues in total, by counting solutions
of $(p\mp1)j=0$ apart from zero. In an orbit of size four the
first return up to sign is at the second power, so
$p^2j=\pm j$. For $a=3$ no such orbit exists since the
order up to sign divides $a$. For $a\ge4$ there are at most
$(p^2-2)+p^2=2p^2-2$ such residues. Counting each residue
first with weight $1/6$, and allowing the extra weight needed
for the short orbits, gives
\[
 |\mathcal R|\le\frac{Q-2}{6}+\frac{2p-2}{3}+\frac12+
       \mathbf1_{a\ge4}\frac{2p^2-2}{12}.
\]
For $a=3$, $p\ge3$ one has $Q>8p-9+15/(Q-1)$.
For $a\ge4$ and $p\ge2$ one has
$Q>2p^2+8p-11+15/(Q-1)$, as follows already at $Q=p^4$
by expansion about $p=2$. These are exactly the inequalities
ensuring that the displayed upper bound is below
$(Q^2-6)/(4(Q-1))$. At $p=2,a=3$ one has $s=7$ and a
single orbit, which also suffices.
\end{proof}

\begin{theorem}[Opposite outcomes in every characteristic]\label{opposite}
For every prime $p$ there are two sets of fully ramified data
of the same degree over a common field for which generic contact of
the ratio holds in one case and contact is impossible in the
other. One may take $Q=p^4$, $s=p^2+1$, except at $p=3$,
where $Q=3^6$, $s=28$ work. The obstruction occurs between nonadjacent marks.
\end{theorem}
\begin{proof}
For the positive case use three pairs $(1,-1)$ modulo $s$.
Every pair contributes one to every weight for every character.
Hence all weights are three, and the extreme tests alone prove
generic equality in any characteristic by Lemma~\ref{middle}.

For the negative case first take $p\ne3$. Form six pairs
$(a_i,b_i)$ from the appropriate row below, with $r=p-1$.
\[
\begin{array}{c|cccccc}
p\bmod 5\ne3 &(0,0)&(1,1)&(0,r)&(r,r)&(r,r)&(r,r)\\
p\bmod 5=3 &(0,0)&(3,3)&(0,r)&(r-2,r)&(r,r-2)&(r,r)
\end{array}
\]
The second row only occurs for $p\ge13$. Set $D_i=a_i+pb_i$
and $t_i=p^2-D_i$. These are positive and at most $p^2$.
The two digit sums are $3p-2,4p-3$, giving $\sum_i t_i=2s$.
For the unit condition it suffices to check $D_i+1$ modulo
$p^2+1$. The three common pairs give residues $1,-p,-1$.
For $(1,1)$, a common prime divisor of $p+2$ and $p^2+1$ must
divide five and would force $p\equiv3\bmod 5$. In the second
row the other residues are $4+3p,-3,-1-2p$. A common divisor
of $p^2+1$ with $4+3p$ divides $25$, and one with $-1-2p$
divides five. Both residues are nonzero modulo five here.
Also $p^2+1$ is never divisible by three.

At $j=1$ the exponents $N_i=(p^2-1)t_i$ have digits
\[
                 (a_i,b_i,r-a_i,r-b_i).
\]
The weights in order are $2,3,4,3$. The first label is absent
for the entire ascent. For $p=3$ take the units $(27,23,3,1,1,1)$ modulo $28$.
They sum to $56$. The exponents are $26$ times these units.
Their first three digits represent respectively
$0,4,24,26,26,26$, with the last three digits complementary.
The digit sums are $7,9,8,5,3,4$, giving weights $2,3,4,4,3,2$.
Again the first exponent is zero in the first two places.
Lemma~\ref{necessity} prohibits contact in this sector.
In both constructions $p^{a/2}$ is
$-1$ modulo $s$. The pointwise conclusion of
Theorem~\ref{simultaneous} therefore excludes merged equality.
\end{proof}
\section{A finite test independent of the extension degree}\label{uni}
The next argument applies to all primes. It controls the valuation
of a product whose length is allowed to grow with the field of
definition. We first work in finite dimension with estimates
independent of that dimension.

\subsection{An integral bound for semilinear iterates}
Let $\cO$ be the integers of a finite unramified extension of
$\mathbb Q_p$ and let $\sigma$ be a field automorphism with
$\sigma^h=1$. Take $L_0=\cO^n$, where $n>0$ is arbitrary.
For a $\sigma$-semilinear map $A$ on its fraction space write
$\tau(A)$ for the smallest valuation of an eigenvalue of the
linear map $A^h$, divided by $h$, with valuation $+\infty$ for
zero. Suppose row $i$ of the matrix of $A$ in the given basis is
divisible by $p^{w_i}$ with $w_i\ge0$ integral. Write $R(t)$ for
any upper bound for $\#\{i:w_i<t\}$.
\begin{lemma}\label{lattice}
Let $c\ge1$ be an integer and put $C=2cR(2c)$,
$J=1+CR(C+c)$. Then
\[
 \tau(A)\ge c \quad\Longleftrightarrow\quad
            A^j L_0\subseteq p^{cj-C} L_0\quad(1\le j\le J).
\]
\end{lemma}
\begin{proof}
Write $B=p^{-c}A$ and $L_\infty=\sum_{j\ge0}B^j L_0$.
The slope inequality is equivalent to boundedness of this sum.
Indeed, integral eigenvalues of $B^h$ give an integral
characteristic polynomial, so its powers are bounded by
Cayley--Hamilton. The $h$ possible remainders preserve boundedness.
Conversely, if the sum is bounded, it is a lattice stable under
$B^h$, giving the eigenvalue bound.

Suppose first the sum is bounded. In a new integral basis $e_i$
of $L_0$, a basis of $L_\infty$ is given by $p^{-b_i}e_i$ for
$b_i\ge0$. Put $b_*=\max b_i$. In the enlarged lattice basis the
matrix $D$ of $B$ is integral. Its entry in row $i$, column $j$
equals $p^{b_i-b_j}$ times the entry in the $e$ basis. The latter
entries have valuations at least $-c$. Consequently $D_{ij}$
is zero modulo $p$ whenever $b_i>b_j+c$.

The reduction of $L_\infty$ modulo $pL_\infty$ is generated by
iterating the reduced map on the coordinate space with $b_i=0$.
Thus for every multiple $t$ of $c$ with $0\le t<b_*$ the
coordinate subspace $b_i\le t$ cannot be stable. Choose an entry
$D_{i_t j_t}$ nonzero modulo $p$ with $b_{i_t}>t\ge b_{j_t}$.
We have
\[
 t<b_{i_t}\le t+c,\qquad t-c<b_{j_t}\le t.
\]
Both lists of chosen indices have no repetitions. In increasing
order of $t$, the indicated square submatrix is upper triangular
modulo $p$ with unit diagonal, because a later selected row
exceeds any earlier column in depth by more than $c$.
If there are $r$ choices, the corresponding minor of $A$ in
the $e$ basis has valuation
$rc-\sum_t(b_{i_t}-b_{j_t})\le r(c-1)$.
On the other hand every $r$-minor in the original basis has
valuation at least $2c(r-R(2c))$ from its rows. This lower bound
persists under integral basis change on both sides, including
the twist of the source. Therefore $r\le2R(2c)$ and
$b_*\le cr\le C$, also when $b_*=0$. This proves the required
bounds for all iterates.

Conversely suppose the finite inclusions hold and set
$L_i=\sum_{j=0}^i B^jL_0$ for $i\le J$. These lie in $p^{-C}L_0$.
In the original basis all coordinates of $B^jL_0$ with
$w_i\ge C+c$ are integral by applying $B$ to the preceding
bounded iterate. Thus $L_J/L_0$ has length at most $CR(C+c)$.
Two successive lattices in the chain must be equal. Equality
makes that lattice stable under $B$, proving boundedness.
\end{proof}

\subsection{Application to the determinant}
Assume there is a mark and rotate the period to start there.
For $k=2,3$ write $D_k=(k-1)a_3$. At each step in the
height-$<N$ transfer used for $\Delta_N$, take exterior power
$k$ and divide by $p^{(k-1)\mathbf1_{\rm target\ weight=3}}$.
This gives integral matrices since the smallest total target
height is $k-1$ at three and zero elsewhere. Use the actual
Teichm\"uller entries and omit the unit $\gamma_h$. Let $U_N$
be their product over a single period including successive
twists. At a point over $\F_{Q^h}$ take $\sigma$ to be inverse
$Q$-Frobenius on the Witt ring and set
$A_N(v)=\sigma(U_N v)$. Then $A_N^h$ is the normalized
$k$th exterior power of the product defining $\Delta_N$ up
to a unit, since the rightmost factor of $A_N^h$ is
$\sigma^h(U_N)=U_N$. Row weights in Lemma~\ref{lattice} can
be taken to be the total heights of target $k$-subsets in the
marked layer. This is the final step of the period and has
no divisor. The count $R(t)$ of such subsets of weight $<t$
without truncation is finite and independent of $N$.

For fixed $h$ and point the numbers $\tau(A_N)$ stabilize as
$N$ grows. In fact \eqref{prod} inverts to give
\begin{equation}\label{invert}
 \Delta(T)=\prod_{j\ge0}
 P_h(p^{-hb}Q^{hj}T)^{\binom{j+4}{4}} .
\end{equation}
This follows by convolution of $(1-z)^5$ with $(1-z)^{-5}$,
with convergence coefficientwise. The reciprocal-root valuations
of this product divided by $h$ are the lists $x_i-b+aj$ with
the indicated multiplicities. For a direct justification truncate
the product in $j$. The valuations of the omitted factors tend
to infinity in positive degree, and the lists have only finitely
many entries below each fixed bound. All initial finite segments
of the Newton polygons consequently stabilize. For the transfer
determinants the valuation bounds at degree $r$ grow superlinearly
in $r$, uniformly in $N$, since there are only finitely many
states below any fixed height and $r$ distinct states are selected.
Hence the supporting lines of any fixed bounded slope are decided
by finitely many coefficients. Their relevant valuations stabilize
by coefficientwise convergence. This proves the claim by the
Newton polygon rule for finite determinants and the eigenvalue
description of exterior powers. Write $\tau_k$ for the stabilized
value. It is the sum of the $k$ smallest entries in the lists
of \eqref{invert}, less $D_k$.

For $k=2,3$ and any integer $c\ge1$, the condition $\tau_k\ge c$
is closed and given by the finite tests of Lemma~\ref{lattice}.
Here are details on uniformity. In the $j$th iterate it suffices
to work modulo $p^{cj}$ to test the lower bound $cj-C$.
Each term visiting a target of height at least $cJ+2$ is already
zero at that precision, because at most two powers were removed
at that step and all the other steps are integral. Even the
initial states are bounded. By the column margins
$|v|\le p|v'|+3(p-1)$ and $|v'|<cJ+2+2$ for a relevant
first target. Thus $N=p(cJ+7)$ suffices. This proves that for
all larger $N$ the tests are identical after discarding irrelevant
rows and columns. Applying the $Q^j$-power Witt Frobenius to
the matrix of the $j$th iterate removes inverse twists without
changing valuations. The entries are now finite expressions
in Teichm\"uller lifts using only forward twists. Their required
initial Witt coordinates are polynomials over $\F_p$, by the
integral Witt addition and multiplication laws. Factors from
$t$ are handled as $(t/p)$ raised to the selected heights
times the remaining integral powers of $p$.
This gives the asserted closed test. It is valid over all finite
fields of definition. Passing to a larger field powers the
reciprocal roots and gives the same normalized slopes.

Let $X_k=\sum_{i=1}^k x_i$ be the Newton ordinate. For $k=3$
and $1\le c\le m_*+1$, when $d>m_*$, the test just obtained says
\begin{equation}\label{threshold}
 \tau_3\ge c\quad\Longleftrightarrow\quad X_3\ge3b+2a_3+c .
\end{equation}
Indeed any selection involving a positive shift costs at least
$a+a_3$ after subtracting $3b$, by the bound at two, and
$a-a_3\ge d\ge m_*+1$. The same reasoning gives
$\tau_2\ge1$ exactly when $X_2\ge2b+a_3+1$.
One also has an integrality statement when the $k$th entry
of the combined list in \eqref{invert} is strictly below the
next. For large $N$ the smallest valuation of an eigenvalue
of $A_N^h$ then occurs simply. Its eigenline is defined over
the unramified coefficient field by uniqueness and is stable
under $A_N$, which permutes eigenvalues by $\sigma$ and has
nonzero $h$th power on this line. The valuation on that line
for $A_N^h$ is $h$ times an integer by semilinearity. Thus
$\tau_k$ is an integer at a strict break.

\subsection{A geometric upper bound from binary forms}\label{conic}
Take six distinct dual evaluation points on a smooth conic,
using evaluation of binary quadratics. The resulting lines are
in general position by interpolation. We recall the exterior
square argument of \cite{L}
with the estimates needed here. Evaluating linear binary forms
at the same points gives a character sum on $\PP^1$ and a
degree-four polynomial $\prod_i(1-\alpha_i T)$ with the positive
sign in the exponential by \cite[Theorem~4.7]{AS}. For binary
forms of degree $j$, write $S^{(j)}$ for the sum over their
projective classes at the given field of size $q=Q^h$. Then
\[
                    1+\sum_{j\ge1} S^{(j)}T^j
                        =\prod_{i=1}^4(1-\alpha_i T).
\]
In fact a form represents an effective divisor. Its weight is
multiplicative on divisors, independent of scaling and, at
a closed point, given by norm from a geometric representative.
The Euler product thus has logarithmic coefficients given by
the linear-form sums over the successive extensions divided by
the extension indices. The same argument over each extension
gives the products $\alpha_i\alpha_j$, $i<j$, as the six plane
reciprocal roots.

Let $z_i$ be the increasing valuations of the $\alpha_i$ divided
by $h$. Their total is
\[
                 V=4a_1+3a_2+2a_3+a_4.
\]
Indeed evaluation of quartics gives a hyperplane in six variables
with every coefficient nonzero by interpolation. Enforcing its
equation by additive orthogonality in $S^{(4)}$ leaves $q^{-1}$
times six Gauss sums up to a unit. The zero additive parameter
has zero contribution and the other $q-1$ parameters give equal
sums by the character relation, cancelling projective division.
The Gauss sums have exponents complementary to the $N_i'$ in
Lemma~\ref{exp}, so the normalized valuation is
$\sum_c(6-w_c)-a=V$.

On a nonempty open of evaluation points one has $z_1=a_1$
if $a_2>0$, and $z_4=a-a_5$ if $a_4>0$. To justify the first
assertion, use the same transfer with two coordinate forms and
four moving forms, replacing the central weight three by two
in the definitions of height and baseline. The sums of the row
and column margins still agree, the cost proof and greedy
construction use only these sums and the nonnegative compositions,
and the sign $(-1)^{n-1}$ in Lemma~\ref{exp} still gives the
determinant in \eqref{prod} after using the positive exponential.
The baseline is $a_1$, and the height-zero state at weight two
is unique. Thus the nonzero one-period trace polynomial gives
the smallest valuation on an open by the same repetition argument.
There is a strict break there since choosing two distinct states
forces an extra cost at that weight. The second assertion follows
by applying the same calculation to inverse characters and using
duality on the punctured line, which replaces each $z_i$ by
$a-z_i$ in reverse order. The clean extension and affine argument
of Section~\ref{sec:arithmetic} applies in dimension one.

The three smallest pair sums have total
\[
             \min\{2z_1+V,\,2V-2z_4\}.
\]
Thus if $a_2\ge a_4$ and $a_2>0$ the first expression is
$3b+2a_3+a_4$. If $a_4\ge a_2$ and $a_4>0$ the second
is $3b+2a_3+a_2$. In particular the conic attains the middle
comparison ordinate when exactly one kind of mark occurs.
Indeed either displayed candidate then equals that ordinate
for the prevailing type, and the universal lower bound prevents
the other from being smaller. The bounds at two and four force
a strict break at three there, so its coefficient attains the
bound and Lemma~\ref{middle} applies.
When both occur, on the intersection of the two curve opens
we get
\begin{equation}\label{conicvals}
 X_2=z_1+V-z_4=2b+a_3,\qquad X_3=3b+2a_3+m_* .
\end{equation}
Both statements involve only extreme slopes on the line.

\subsection{Only the third ordinate can move}
With no marks, or with just one type, Lemma~\ref{middle} and
the conic argument give generic contact. Assume both types
occur. Equation~\eqref{conicvals}
gives equality at two on the conic.
To see that the equality persists generically, use the
integral normalized exterior-square matrix $A_N$ modulo $p$.
Its outputs are supported on the fixed finite set of minimum
target pairs, and from the second iterate only the restriction
to that set matters. This restriction is independent of $N$
for large $N$, by the height cutoff above. In dimension $r$ a
semilinear map over a perfect field is nilpotent precisely if its
$r$th iterate vanishes, since dimensions of its iterated
images decrease strictly until they stabilize. Nilpotence is a
closed condition by clearing inverse twists as before. It is
equivalent at a finite point to all eigenvalues of $A_N^h$
having positive valuation, by reduction of the characteristic
polynomial. Hence $\tau_2=0$ is open and contains the conic
witness. This forces $X_2=2b+a_3$ since positive shifts are
too costly. Apply the same argument to inverse characters.

Intersect the resulting opens with both extreme opens when
$a_3>0$. The endpoint agrees with the target by
Lemma~\ref{middle}. Duality now fixes $X_4$ as well. If $a_3=0$
the first two and final two entries coincide within their
respective pairs by the baseline inequalities at one and five.
The only freedom left is \eqref{adjusted} with
$0\le\delta\le d/2$ by convexity. If $\delta<d/2$, there is
a strict third break and positive shifts in \eqref{invert}
do not affect the first three entries, since
$a_3+d/2<a$. Hence $\delta$ is integral. It remains to bound the displacement and exclude
a fractional midpoint when $d$ is odd.
Apply the same closed test to the square of the normalized
semilinear exterior-cube map, with integer threshold $2m_*+1$.
The final-step row bounds still hold and one uses twice as
many periods per iterate. Indeed the $h$th power of this
$\sigma^2$-semilinear map is $(A_N^h)^2$, hence the slope to
test is exactly doubled. The same height cutoff works with
the constants recomputed at the doubled threshold. The test excludes the conic witness,
so on a nonempty open $\delta<m_*+1/2$. It follows that
$\delta$ is integral and at most $m_*$ in every case.
Finally the closed sets \eqref{threshold} give a nonempty
open on which $\delta$ is constant. To decide whether its
generic value is at least $c$, the finitely many Witt coordinate
polynomials in the test must vanish identically, since the
general-position open is dense. This proves
Theorem~\ref{algorithm} and the upper bound of Theorem~\ref{polygon}.

\section{Disjoint failures and primitive periods}\label{cross}
\subsection{Scalar tests in arbitrary characteristic}
Work with the original matrices of minors of Section~\ref{sec:quotient},
before compression. Every abstract interval from two to two
has nonzero scalar. In fact append three steps from two to two
with digits $p-1$ on a different disjoint pair each time and zero
elsewhere. This gives admissible exponents, as every label sees both
a zero and a positive digit. Telescoping the digit sums recovers
the assigned cyclic weights. With only one kind of mark the conic
argument gives generic contact, so every interval scalar is
nonzero. Complementation and transposition prove the assertion
from four to four.

There is also a fixed nonzero return from four to two with digits
$(p-2,p-2,0,0,0,0)$. Complement and interchange triples to get
an ascent with the first three digits $p-1$ and last three
digits $V=(1,1,p-1)$. The three height-zero states at the source
are $(\one,\e_j)$, and those at the target are
$(\one+\e_r,0)$, with $\e_j$ a coordinate vector. In entry $r,j$
the margins are $p\e_r$ and $V-\e_j$. The unique table has all
mass on row $r$ with entries less than $p$. Factoring row
monomials $\prod_l X_{rl}^{V_l}$ and column factorial units
leaves the determinant of the entrywise reciprocals
$(X_{rj}^{-1})_{r,j}$. Its six distinct monomials prove the claim.

The completion in the proof of Lemma~\ref{van} now works for
every ascent missing a label, without any assumption on suffix
rows. Append the three loops and fixed return from that proof.
Their scalars are nonzero by the two preceding paragraphs.
Lemmas~\ref{necessity} and~\ref{middle} force vanishing of the
original scalar. Complementation treats every failed descent.

For completeness we give the positive one-step argument adapted
from \cite[proof of Theorem~10.2]{L}. Take positive digits $n_i$
on an ascent and order their complements as
$A\le B\le C\le D\le E\le F$. Their sum is $2(p-2)$.
First arrange labels so that the complements on the axes are
$u=(B,A,C)$ and the moving digits are
$v=(p-1-E,p-1-F,p-1-D)$. In entry $r,j$ the margins are
$u+p\e_r$ and $v-\e_j$. Every table has entries below $p$
by its columns, hence a nonzero coefficient. Give each table the
weight obtained by summing the four northwest rectangle totals
with side lengths $i,l\in\{1,2\}$. Write $U_i,V_l$ for the
respective prefix sums of $u,v$. A unique table maximizes all
four totals simultaneously, with maxima
\[
        \min(U_i+p\mathbf1_{r\le i},V_l-\mathbf1_{j\le l}).
\]
Indeed intersections of consecutive intervals of the prescribed
lengths achieve the bounds, and the rectangle totals and margins
recover each cell by differencing.

For a determinant permutation $\pi$ and a fixed rectangle the sum
of these maxima for $j=\pi(r)$ is independent of $\pi$ except
when $U_i<V_l\le U_i+p$. In that case a constant is decreased
by $\#\{r\le i:\pi(r)\le l\}$. This follows by testing when the
subtraction of one changes the minimum. The reverse permutation
minimizes all these counts. The condition holds for $(1,2)$
and $(2,1)$ since $V_2=p+1+U_3-v_3$, $V_1=p-1-E$ and
$A+C+D,A+B+E\le p-2$ by comparison with complementary triples.
These two counts alone force $\pi(1)=3$ and $\pi(3)=1$ at the
maximum. The leading term of the determinant is therefore unique.

To return to the original order, complete this ordered ascent by
the same three loops and fixed return as above. All interval
scalars are nonzero, giving generic contact. Permuting the entire
character tuple and the six lines together preserves that property.
Indeed choosing three new axes is an invertible change of projective
coordinates on the general-position open, and any rescaling
contributes only a unit to the reciprocal roots. Thus the reordered
ascent also has nonzero scalar by Lemma~\ref{middle}. This proves
the one-step case of Theorem~\ref{A}, including descents
by complementation.

\subsection{An additive lower bound}
Choose $\nu>0$ failed intervals with disjoint endpoints. In the
normalized exterior cube of Section~\ref{uni} attach to each
selected interval the step entering its initial mark. These
enlarged blocks are disjoint as sets of steps, since the
underlying intervals are between successive marks and share no
endpoint. Cut the cyclic word immediately before one such block.
Even if this is not the original cut, the characteristic
determinant of the full $ah$-step product is unchanged by cyclic
rotation, by $\det(1-AB)=\det(1-BA)$ for rectangular factors.
Keep the twists attached to their own steps.

Modulo $p$ each normalized step has image supported on minimum
target triples. In particular the first step of a block outputs
only the unique minimum triple at the initial mark. The remaining
steps map this triple to the unique minimum triple at the final
mark with scalar zero by the failed interval argument. The
powers of $t/p$ at minimum height only contribute unit factors.
Thus every entry of the whole block is divisible by $p$, at
every finite point, for every truncation retaining the minimum
triples. The $h$-fold circuit is divisible by $p^{h\nu}$.
An integral matrix divisible by that power has all eigenvalues
divisible by it in the valuation sense. Passing to the limit in
\eqref{invert} bounds the sum of its three smallest list entries
below by $2a_3+\nu$. The three unshifted smallest entries have
at least this sum, proving $X_3\ge3b+2a_3+\nu$. When $\nu=0$
the bound was proved in Lemma~\ref{middle}. This finishes
Theorem~\ref{polygon}.

\begin{proposition}\label{primitive}
For every prime and every $r\ge1$ there are words of least period
$a$ with $\delta=r$, where $a=2r+1$ for odd primes and
$a=3r+1$ for $p=2$.
\end{proposition}
\begin{proof}
For odd $p$, repeat $r$ times the ascent and descent
\[
 (0,p-1,p-1,p-1,p-1,2),\qquad(p-2,p-2,0,0,0,0).
\]
Insert a loop at four with digits $(0,0,p-1,p-1,p-1,p-1)$
immediately before the last descent. For $p=2$ use the
two-step ascent $001111,101111$ through three, the descent
$000000$ and the inserted loop $111100$. In both cases the
digit sums give the stated weights. Each label sees a positive
digit and a digit below $p-1$. Each ascent misses a label and
these $r$ intervals share no endpoints. Since $a_2=r$ and
$a_4=r+1$, the lower and upper bounds coincide. Any repetition
multiplicity would divide both counts, proving primitivity.
\end{proof}

\subsection{A quantitative comparison for cyclic covers}
For the cover of Section~\ref{sec:cyclic}, attach subscripts $j$
to $d,\nu,\delta$ to indicate the character. Denote the merged
actual and comparison lists by $x$ and $y$, respectively. Then
\[
       \sum_i(y_i^2-x_i^2)
       \ \ge\ 2\sum_{j=1}^{s-1}\nu_j(d_j-\nu_j)
\]
at every point. Generically the left side equals
$2\sum_{j=1}^{s-1}\delta_j(d_j-\delta_j)$.
Indeed in each character replace the comparison slopes by
\eqref{adjusted} with $\nu_j$ in place of $\delta_j$.
They remain ordered and have the same total. Every actual
partial sum dominates the corresponding modified partial sum,
by endpoint constancy and the pointwise bounds at one through
five. Integrate the positive-part inequality in the proof of
Theorem~\ref{simultaneous} from zero to any common upper bound
for the slopes. The constant and linear terms cancel, giving
the desired comparison of squares. The change in the two central
squares is exactly $2\nu_j(d_j-\nu_j)$. For the generic assertion
use Theorem~\ref{polygon} on the common open of all characters.

\subsection{Questions separated by the bounds}
The all-prime interval conjecture asks whether $\nu=0$ always
implies $\delta=0$. A stronger proposed formula was $\delta=\nu$.
It fails by Theorem~\ref{gaps} below.
Theorem~\ref{polygon} proves it when the matching saturates the
smaller class, and also when no interval fails and all changes
are direct. Theorem~\ref{algorithm} decides individual instances.
An obstruction to extending the generic ordinarity statement
for covers of the line in \cite{Ord} to the plane is already
given by Theorem~\ref{opposite}. The conic calculation identifies
a further distinction. For both marked weights present the
generic third ordinate on the conic exceeds the generic ambient
one by exactly $m_*-\delta$. This gap attains both extremes.
Proposition~\ref{primitive} gives zero. For the other extreme use
the two-step word with digits $(p-1,p-1,p-1,p-1,1,1)$ followed
by their complements. It has the required sums and admissible
exponents, with both changes passing, so $\delta=0$ and $m_*=1$.
This concerns the third ordinate of the character factor and
makes no assertion about the cohomology of a resolution.

\section{Long intervals and a counterexample to the matching formula}\label{long}
We first remove the restriction on the length of changes in the
absence of intermediate threes. Then we show that the natural
matching of consecutive failures can underestimate the displacement
by an arbitrarily large amount.

\subsection{A test using only three tables}
Take an interval from two to four of length $l$. Put $P=p^l$
and let $n_i=D_i(I)$, so that $\sum_i n_i=4P-2$. Assume all
$n_i$ positive. Permute the six labels and write
\[
    (A,B,C)=(P-1-n_i)_{1\le i\le3},\qquad
    (a',b',c')=(n_i)_{4\le i\le6}.
\]
We use orders with
\begin{equation}\label{corner}
              A+B<a',\qquad B+C<c'.
\end{equation}
There is always one such order. In fact, write the six
complements in increasing order $s_1,\ldots,s_6$, and take
$(A,B,C)=(s_2,s_1,s_3)$ and $(a',b',c')$ complementary to
$(s_5,s_6,s_4)$. The two required triple sums of complements
are at most $P-2$ by comparison with the remaining triples,
since the total is $2(P-2)$.

For an integer $x$ write $x_T$ for its least residue modulo
$T$. At a cut $i$, $0<i<l$, set $T=p^i$ and use $w_i$ for the
weight there, numbering locally from zero. Then
\[
   a'_T+b'_T+c'_T-(A_T+B_T+C_T)=(w_i-3)T+1 .
\]
If a cut of weight one has $b'_T=0$, take the \emph{last}
such cut and set $t=A_T-a'_T$ there. Otherwise put $t=0$.
This gives $0\le t\le\min(A,b'-1)$. Indeed at that cut the sum
of the six short digits $(n_j)_T$ is $T-2$, so
$1\le A_T-a'_T\le T-1$, while $b'\ge T$.
Form the following three tables, indexed by $r=1,2,3$ in order:
\begin{equation}\label{nw3}
\begin{gathered}
 E_1=\mat{a'&b'&c'-1-B-C\\0&0&B\\0&0&C},\qquad
 E_3=\mat{A&0&0\\ B&0&0\\a'-1-A-B&b'&c'},\\
 E_2=\mat{A-t&t&0\\a'-A+t&b'-1-t&c'-C\\0&0&C}.
\end{gathered}
\end{equation}
Every cell is nonnegative and less than $P$ by \eqref{corner}
and the column sums. For each table and cut form the two vectors
\[
 x_{r,k}=\left\lfloor\frac{\sum_j ((E_r)_{kj})_T}T\right\rfloor,
 \qquad
 y_{r,j}=\left\lfloor
 \frac{\mathbf1_{j=4-r}+\sum_k((E_r)_{kj})_T}T
 \right\rfloor .
\]
The test at a cut of weight three is that the three pairs
$(x_r,y_r)$ be distinct and their three values of $|x_r|$
be $0,1,1$ in some order.

\begin{theorem}[Three-table certificate]\label{three}
If \eqref{corner} and the tests at all cuts of weight three
hold in one ordering, the interval scalar is nonzero.
In particular every passing change with no intermediate
three has nonzero scalar, at every prime and in every length.
Complementation gives the corresponding test for descents.
\end{theorem}
\begin{proof}
Work before compression and with nine independent variables.
Use the individual state matrices of Lemma~\ref{middle},
retaining height zero at weights one, two, four, five, and
heights zero and one at three. Multiply every row arriving at
a cut $i$ of weight three by $z_i$ to the power of the row
height, using auxiliary variables \emph{after} Frobenius twisting.
In the determinant of the three-by-three composite extract the
coefficient of $\prod_i z_i^2$. Cauchy--Binet gives precisely the
interval scalar, since three distinct states at a three have
total height at least two, with equality just on the required
triples. We shall work with the ordinary determinant expansion of
this same expression.

A path from source $j$ to target $r$ gives a table
$E=\sum_{k=0}^{l-1}p^k A_k$ by \eqref{margins} with row margins
$(A,B,C)+P\e_r$ and column margins $(a',b',c')-\e_j$.
At a cut the partial table $\sum_{k<i}p^k A_k$ is entrywise at
least $E_T$, the table of least residues. The difference consists
of nonnegative multiples of $T$. For the ordinary digit
decomposition of $E$ the partial table equals $E_T$ at each cut.
Telescoping \eqref{margins} recovers exactly the vectors
$x=u-\one$ and $y=v$ by the floor formulas above with source
$j$ in place of $4-r$. In fact the row margins are
$(A_T,B_T,C_T)+Tx$ and the column margins are
$(a'_T,b'_T,c'_T)+Ty-\e_j$. These equalities also prove the
converse by differencing consecutive cuts. In particular $x,y$
are nonnegative and $|x|-|y|=w_i-3$. Any increase in the partial
table increases the height by the sum of the added multiples.

We check the digit decompositions of \eqref{nw3} at the remaining
cuts. At weight one the sum of the six short digits is $T-2$.
The first and third tables have $x=0$, since their principal
row has no excess after reduction. For example in $E_1$ the last
cell in that row has residue $A_T-a'_T-b'_T\ge0$, by the short
digit sum. For $E_3$ the analogous residue is $C_T-b'_T-c'_T$.
For $E_2$ write $t_T=t\bmod T$. We have
\[
          0\le t_T\le A_T,\qquad
          a'_T+t_T\le A_T .
\]
Indeed when $b'_T=0$ one has $t_T=A_T-a'_T$ by reduction from
the last such cut. When $b'_T>0$ one has $t_T<b'_T$, as $b'$
is divisible by the modulus of the last zero cut if present,
and $A_T\ge a'_T+b'_T+1$. Thus the first row causes no carry.
If $b'_T>0$, the residues in the middle row are
\[
 T+a'_T-A_T+t_T,\qquad b'_T-1-t_T,\qquad T+c'_T-C_T.
\]
They sum to $B_T$. If $b'_T=0$ the first two entries instead
have residues $0,T-1-t_T$, again giving sum $B_T$.
In all cases $x=0$, as required. The three values of $y$ are
$2\e_3$, either $\e_1+\e_3$ or $\e_2+\e_3$ according as
$b'_T>0$ or $b'_T=0$, and $2\e_1$, respectively.

At weight five the six short complements sum to $T-4$.
Every short moving digit is therefore at least $3+A_T+B_T+C_T$.
Moreover $t_T\le A_T$ by reduction if $t>0$, since this
cut must follow the last zero cut. Each column of each table
now has residue sum equal to its short moving digit minus the
source indicator. For the second table one simply subtracts
$A_T-t_T,t_T+1,C_T$ respectively from those digits in the
middle row. Thus $y=0$ in all cases and $x_r=2\e_r$. At weight three the
assumed tests give the required heights. Hence the three digit
paths contribute at the chosen auxiliary multidegree with
nonzero factorial coefficients.

To prove uniqueness, denote the northwest $i$ by $j$ rectangle
total of the sum of the three path tables by $R_{ij}$.
Maximize lexicographically
\[
                      (R_{12},R_{21},R_{22},R_{11}).
\]
For a fixed path table, a rectangle total is bounded by the
smaller of its row and column prefix sums. The permutation
argument of Section~\ref{cross} applies to the first two rectangles
with $P$ in place of $p$, by \eqref{corner}. Thus their two
upper bounds together force the reverse permutation. The
displayed tables attain both bounds separately in each path,
for any permitted $t$. For this permutation, equality forces
the entire first two columns into row one of $E_1$, and the
entire first two rows into column one of $E_3$. Their margins
now determine both tables. In $E_2$ it forces the northeast
and southwest cells to vanish. Maximizing $R_{22}$ puts all
of row three of $E_2$ in column three, leaving exactly the
displayed form with $t$ replaced by an unknown shift $t'$.
Maximizing $R_{11}$ minimizes $t'$.

If $t>0$ and $0\le t'<t$, at the last zero cut the middle
row of that table has residues
$T+a'_T-A_T+t',T-1-t',T+c'_T-C_T$.
They sum to $B_T+T$, too large for a weight-one cut even
before adding any multiples of $T$. Thus the minimum feasible
shift is $t$ itself. With all tables determined, any decomposition
other than the ordinary digits must increase some partial table,
since the partial tables and the totals recover the steps.
This increases a height, which violates either a zero-height
constraint or the extracted multidegree. Consequently exactly
one term attains the maximum and its coefficient is nonzero.
This proof uses no assumption on the coefficients at indices
at least $p$. The argument by completing with loops and a fixed
return in Section~\ref{cross} transfers nonvanishing to the
original order of labels.
\end{proof}

\begin{proposition}[One interior three]\label{initial}
Suppose an ascent has exactly one interior cut of weight three,
at position $i_0$, and put $T=p^{i_0}$. If the six residues $(n_j)_T$
are positive, its scalar is nonzero at every prime.
For a descent the corresponding hypothesis is that all six
residues are less than $T-1$.
\end{proposition}
\begin{proof}
Complementation reduces the claim to an ascent. The six
residues at $T$ sum to $3T-2$. Call a split into complementary
triples balanced if both residue sums are at least $T$. Among the
ten splits at least six are balanced. Indeed two triples with
sums at most $T-1$ must share at least two labels. Otherwise
their union and the at most one remaining residue would contribute
at most $3T-3$, below $3T-2$. Any family of triples on six
labels with pairwise intersection at least two has size at most
four. To see this, take two distinct members $123,124$.
Every member contains $12$ or lies in $1234$. If a member
avoids the pair $12$, a triple containing $12$ must also
lie in $1234$. This proves the bound.

From each balanced split pick one triple with full $n_j$ sum
at least $2P-1$, possible by the total sum. Two picked triples
must intersect in exactly one label, by the same bound and
because disjoint triples would be complementary. Assign their
common label to the axis with complement $B$ and the omitted
label to the column of $b'$. Assign the other two members of
the first triple to $A,a'$ and those of the second to $C,c'$,
using the convention above. The two full sums imply
\eqref{corner}. Balance on the complementary triples gives
\[
 1\le a'_T+b'_T-A_T\le T-1,\qquad
 1\le c'_T+b'_T-C_T\le T-1 .
\]
Indeed the residue sum for the triple indexed by $A,a',b'$
is $T-1-A_T+a'_T+b'_T$ and lies between $T$ and $2T-2$.
The other inequality follows in the same way.

Keep $E_1,E_3$ as in \eqref{nw3}. At $T$ their principal row
sums after reduction are $T+A_T,T+C_T$ by these inequalities.
Their row carry vectors are therefore $\e_1,\e_3$.
For the middle table use
\[
 E_2=\mat{A-t&t&0\\a'-A+t&b'-1-t-s&c'-C+s\\0&s&C-s},
 \qquad
 t_0=(A_T-a'_T)_+,\quad s_0=(C_T-c'_T)_+ .
\]
Set $s=s_0$ and initially take $t=t_0$. We have
$t_0+s_0\le b'_T-1$. This follows from positivity of $b'_T$
and the two inequalities if either shift is zero. Otherwise
the sum is $b'_T-B_T-1$ by the cut equation.

There is one adjustment. If $t_0=s_0=0$ and some earlier cut
$U=p^i$ has $b'_U=0$, take the last such cut and set
$t=A_U-a'_U$. Such a cut has weight one, since at weight five
every short digit is positive. As in Theorem~\ref{three},
$0<t<U$. The relations $U\mid T$ and $U\mid b'$ give
$t\le A_U\le A_T$ and $t<U\le b'_T$.
Thus in every case
\[
 t_0\le t\le A_T,\quad s_0=s\le C_T,\quad t+s\le b'_T-1.
\]
All cells are nonnegative by \eqref{corner} and the column sums
bound them by $P-1$. At $T$ the reduced first column of $E_2$
has sum $a'_T$, since $0\le A_T-t\le a'_T$. Likewise the
third has sum $c'_T$ and the middle column has sum $b'_T-1$.
This gives height zero at $T$ and completes the required
triple of distinct states there.

We check the other cuts $U=p^i$, using the preceding theorem
for the two outer tables. If $t_0=s_0=0$, the possible adjustment
is exactly the rule of Theorem~\ref{three}, since $b'_T>0$
excludes any later zero. That theorem's weight-one and weight-five
checks therefore apply throughout. Assume now $t_0+s_0>0$,
so $t=t_0$, $s=s_0$.

At a later cut $U>T$ we have $t\le A_U$, $s\le C_U$ and
$t+s<b'_U$. At weight one, $A_U\ge a'_U+b'_U+1$ and
$C_U\ge c'_U+b'_U+1$ by the short digit sum. Hence the three
middle-row residues are
$U+a'_U-A_U+t,b'_U-1-t-s,U+c'_U-C_U+s$, with sum $B_U$.
The other rows have no carry either and $y=\e_1+\e_3$.
At five the bound $3+A_U+B_U+C_U$ on each short moving digit
from below shows that no column carries, giving $x=2\e_2$.

It remains to handle earlier cuts $U<T$. Whenever $t>0$,
$t_U=(A_U-a'_U)\bmod U$, so the first column of $E_2$
reduces to $(a'_U,0,0)^{\mathsf t}$. The symmetric statement
holds in the third column when $s>0$.
At weight one these positive shifts have residues exactly
$A_U-a'_U$ and $C_U-c'_U$, respectively, whenever present.
The first and last rows thus have no carry. If both shifts
are positive the middle row reduces to $(0,B_U,0)$ by its
margin. Here $y=2\e_2$. If only $t$ is positive the row reduces to
\[
       (0,\ B_U+C_U-c'_U-U,\ U+c'_U-C_U).
\]
Indeed $B_U+C_U-c'_U\ge U$ by the short digit sum $U-2$,
and the middle entry follows by reducing the row margin.
Thus $x=0$ and $y=\e_2+\e_3$. With only $s$ positive we get
$x=0$ and $y=\e_1+\e_2$ by symmetry. These states are all
distinct from the two outer ones.

At weight five put $d_a=U-1-a'_U$ and similarly define
$d_b,d_c$. Now $A_U+B_U+C_U+d_a+d_b+d_c=U-4$.
Consequently a positive $t$ gives $t_U=1+A_U+d_a$, and
similarly a positive $s$ gives $s_U=1+C_U+d_c$. In particular
\[
 t_U+s_U\le 2+A_U+C_U+d_a+d_c
          \le U-2-d_b=b'_U-1.
\]
The middle column has no carry. The other columns with positive
shifts were already checked, and those with zero shift have no
carry since $A_U<a'_U$, $C_U<c'_U$. The first and third rows
also have no carry in the zero-shift case, whereas a positive
shift makes its row carry once. At weight five the required
height is zero, which follows from $y=0$ and $|x|-|y|=2$.
The middle table has $x$ distinct from $2\e_1$ and $2\e_3$,
since neither outside row can carry twice.

For uniqueness the first two rectangle maxima of the preceding
proof force $E_1,E_3$ and the displayed form of $E_2$ with
two unspecified nonnegative shifts. At $T$ the two outer
tables already use the whole allowance of two, so the middle
table must have height zero. Its first column can therefore
have residue sum only $a'_T$, and the third only $c'_T$.
A shift smaller than $t_0$ would put a larger entry than $a'_T$
in the first column after reduction. The same applies to $s_0$
in the third column. Thus maximizing $R_{22}$ forces $s=s_0$,
and then maximizing $R_{11}$ forces $t=t_0$ unless the adjustment
was made. In that case $s=0$ and the last zero cut forces
$t$ by the weight-one argument in Theorem~\ref{three}.
The ordinary digit decompositions again give the unique maximum,
proving the assertion.
\end{proof}

The prefix hypothesis is automatic on an ascent when some
earlier interior weight is five. At that earlier cut every
residue is already positive. More generally, on a passing
ascent it suffices to find two triples as in the proof with
positive residue on the omitted label, since only $b'_T>0$
was used. This last test takes at most twenty triples.

For example, take $p=37$ with the three successive digit lists
\[
 (20,32,34,30,31,36),\quad (21,35,4,0,30,16),\quad
 (33,33,35,30,6,8).
\]
The weights are $2,5,3,4$. In this order the complements of the
first three full entries are $(4678,4148,2555)$ and the last
three entries are $(41100,9355,11580)$. At $T=37^2$ the shifts
are $541,558$. At the earlier cut $U=37$ both outer rows of
the middle table carry once, so its row carry vector is
$\e_1+\e_3$ and it is distinct from the two outside states.
Thus the scalar is nonzero. The single sorted ordering and
shift rule in Theorem~\ref{three} would fail its test at $T$
in this example.

\subsection{Obstructions across intervening marks}
Choose any three labels $J$ to be the moving forms. In addition
to all failed intervals between consecutive marks, join any
two marks of opposite weight in either of the following cases.
\begin{itemize}
\item On the forward arc from the two to the four, some label
in $J$ has every digit zero.
\item On the forward arc from the four to the two, some label
outside $J$ has every digit $p-1$.
\end{itemize}
Both arcs include the starting step and exclude the ending step.
Their interiors may contain marks. Denote the matching number
of this bipartite graph by $\mu_J$ and put
$\mu=\max_{|J|=3}\mu_J$. This uses only twenty choices,
independently of the period.

\begin{theorem}[Long-edge lower bound]\label{longbound}
At every point in general position one has
\[
 X_3\ge3b+2a_3+\mu .
\]
In particular $\nu\le\mu\le\delta\le m_*$ and the generic
polygon is determined whenever $\mu=m_*$. In the comparison
of squares in Section~\ref{cross} one may replace $\nu_j$
by $\mu_j$ for every character.
\end{theorem}
\begin{proof}
Use axes outside $J$, which preserves the valuations as before.
At a marked layer call the unique height-zero triple
minimal, and every other triple nonminimal. A segment of
exterior-cube transitions joining two minimal triples along an
added arc is impossible, even if the interior states are
unrestricted. Indeed along any sequence of nonzero minors one
can follow a matching of individual states at every step.
Starting at a two one of the states has $v_j=1$ in the
missing moving column. Then $p v'_j-v_j\ge0$ forces it to
remain positive throughout the arc, contrary to the final four.
For the reverse case use a state with $u_i-1=1$ in the
specified axis at the four. The corresponding inequalities are
$p(u'_i-1)-(u_i-1)\ge0$, again impossible at the other endpoint.

For a consecutive failure not of either special type, it is
still true that the normalized transition between its two minimal
triples is divisible by $p$ by Section~\ref{cross}. To combine
the two assertions, group steps of the normalized exterior cube
between consecutive marks. Each matrix entry in such a group
is divisible by $p$ when its target triple is nonminimal, by
the final row weight. If both endpoints are minimal and the
interval fails, the entry again costs at least one.

For precision about cyclic endpoints, take the $n$th power of
the full $ah$-step product in the height truncation of
Section~\ref{uni}, and expand entries through the marked layers
only. Fix a matching of size $\mu_J$ and repeat it for $hn$
periods. Discard any edge whose forward arc runs past the final
cut or whose starting vertex is the initial cut. At most
$2\mu_J$ edges are lost. The remaining edges have disjoint
endpoints in this expanded word, even when their arcs overlap.
In every nonzero summand an edge with a nonminimal endpoint
can charge the factor entering that endpoint. Otherwise the
edge must be a consecutive failure and can charge its own
factor entering the final endpoint. All charges fall on distinct
factors. The matrix power is therefore divisible by
$p^{(hn-2)\mu_J}$ for $hn\ge2$.
Every eigenvalue of the full product has valuation at least
$(hn-2)\mu_J/n$, hence at least $h\mu_J$ by letting $n$ grow.
Pass to the limit in the height bound as in Section~\ref{cross},
then maximize over $J$. The square comparison follows by the same
convexity argument since $\mu\le m_*$.
\end{proof}

\begin{theorem}[Every positive gap pattern]\label{gaps}
For each prime and integers $1\le k\le r$ there are admissible
words of least period $2r+1$ for odd primes and $2r+2k$ for
$p=2$ with
\[
                     \nu=k,\qquad \mu=\delta=m_*=r .
\]
In particular the proposed identity $\delta=\nu$ is false
in every characteristic, with unbounded error even at $\nu=1$.
\end{theorem}
\begin{proof}
Write $r=r_1+\cdots+r_k$ with all $r_i>0$. A block of size $s$
starts at two and uses $s-1$ loops there, an ascent, $s-1$
loops at four and a descent to two. Concatenate the $k$ blocks.
For odd primes set $u=p-1$ and take the following step lists:
\[
\begin{array}{c|l}
 2\to2 &(0,u,u,0,0,0)\\
 2\to4 &(0,u,u,u,u,2)\\
 4\to4 &(0,u,u,u,u,0)\\
 4\to2 &(u-1,u-1,0,0,0,0).
\end{array}
\]
Add one final loop at two with digits $(u,u,0,0,0,0)$.
In characteristic two, take the two types of
loops to be $101000$ and $101110$ respectively, the ascent
to be $001111,101111$ through weight three, and the descent
$000000$. Append a loop at two after each binary block, with
digits $110000$ except for the last block where it is $010100$.
The sums telescope to give the assigned weights. Each label
has both a positive digit and a digit less than $p-1$. The final
extra loop occurs exactly once, so the period is primitive.

Exactly the $k$ ascents fail among the changes between successive
marks. They have disjoint endpoints. In a block of size $s$,
all $s$ initial twos and all $s$ fours are joined across the
two groups in the new graph, using label one for odd primes or
label two in characteristic two, chosen among the moving forms.
Indeed that label is zero until the descent. These complete
bipartite subgraphs are vertex-disjoint. They give a matching
of size $r$, the total number of fours, and the two bounds on
the displacement agree.
\end{proof}

For example, in characteristic three take one block of size two.
The ordered lists are $022000,022222,022220,110000,220000$.
The weights $2,2,4,4,2$ give $\nu=1$ and the first missing
label on the ascent supplies a complete bipartite graph on
two plus two vertices. Thus $\delta=2$. Formula~\eqref{adjusted}
gives generic valuations $3,3,5,6,8,8$ after division by $h$.

The larger graph adds no obstruction to the zero-displacement
criterion. Every new edge contains a failed change between
successive marks in the same direction, so $\mu=0$ if and only
if $\nu=0$. The question whether $\delta=\mu$ is stronger than
the remaining all-prime sufficiency problem.

\section{Code and reproducibility}
For $p>31$ the interval necessity and both reductions of
Theorems~\ref{B} and~\ref{orbit} still hold. We leave open whether the interval
criterion suffices in the cases with intermediate threes not
decided by Theorem~\ref{three} or Proposition~\ref{initial}, and whether the same third-order
calculation always certifies it. The sufficiency in Theorem~\ref{A} concerns existence on a nonempty open. The field-size
inequality is sufficient and has no asserted converse.
The finite proof uses \texttt{rank.cpp}. The exact commands,
field checks, coefficient checks and output by transition appear
in the companion files. The optional script \texttt{long.py} checks the tables on short
words and fixed longer samples, including $7115$ with a unique
three beyond the first cut in Proposition~\ref{initial}. It also reconstructs the weights,
periods and matchings in $2310$ members of Theorem~\ref{gaps}.
These checks are independent of the proofs in Section~\ref{long}.
The calculation uses no numerical
approximations and no large-extension sampling argument.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908717}{10.5281/zenodo.25908717}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The arguments are presented for independent review. No formal verification is claimed.

\end{document}